\documentclass[12pt,reqno]{amsart}

\advance \topmargin by -\headheight
\advance \topmargin by -\headsep
\evensidemargin \oddsidemargin
\usepackage{amsmath,amsfonts,amssymb,amsthm}
\usepackage{mathtools,booktabs,url}
\usepackage{xcolor,tikz}
\usepackage{microtype}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\expandafter\def\expandafter\UrlBreaks\expandafter{\UrlBreaks\do\_}

\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\allowdisplaybreaks[2]
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{inknavy}{HTML}{233B57}
\definecolor{inkteal}{HTML}{007A80}
\definecolor{inkrust}{HTML}{B94E29}
\definecolor{inkamber}{HTML}{8B6A19}
\definecolor{inkslate}{HTML}{495868}
\definecolor{softgrid}{HTML}{D8E0E8}
\tikzset{
  mechanism/.style={
    x=.95cm,y=.95cm,>=Stealth,font=\footnotesize,
    every node/.style={inner sep=1.7pt,text=inknavy}
  },
  domainline/.style={draw=inknavy,line width=1.1pt,line cap=round,line join=round},
  secondaryline/.style={draw=inkteal,line width=1.2pt,line cap=round,line join=round},
  accentline/.style={draw=inkrust,line width=1.1pt,line cap=round,line join=round},
  axisline/.style={draw=inkslate,line width=.65pt,-{Stealth[length=1.8mm]}}
}

\newcommand{\D}{\mathbb{D}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Hy}{\mathbb{H}}
\newcommand{\Kcal}{\mathcal{K}}
\newcommand{\Gcal}{\mathcal{G}}
\newcommand{\Fcal}{\mathcal{F}}
\newcommand{\Vcal}{\mathcal{V}}
\newcommand{\EE}{\mathbb{E}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\Lop}{\mathcal{L}}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\rin}{r_{\mathrm{in}}}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\conv}{conv}
\DeclareMathOperator{\diam}{diam}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\per}{per}

\title[Generic spectral determination of convex drums]{Generic spectral determination of convex drums}
\author{Xiyu Hu}
\address{School of Mathematical Sciences, University of Chinese Academy of Sciences, China}
\email{hxypqr@gmail.com}
\subjclass[2020]{Primary 58J53; Secondary 35R30, 52A10}
\keywords{Inverse spectral geometry, convex bodies, heat trace, Brownian bridges}
\hypersetup{pdftitle={Generic spectral determination of convex drums},pdfauthor={Xiyu Hu}}

\begin{document}
\begin{abstract}
We prove that a dense $G_\delta$ set of planar compact convex bodies with nonempty interior is uniquely determined, up to Euclidean isometries, by the Dirichlet spectrum among all such bodies. We use the Hausdorff metric modulo isometries. The same conclusion holds on every nonempty slice of fixed area and perimeter, with no restriction on the competing convex bodies. We express the heat trace through the expected area of the inner Minkowski erosion by a scaled Brownian bridge hull. A support-function defect, nonnegative for sufficiently small loops, distinguishes polygons from all other convex bodies by the decay rate of the heat remainder. For a polygon with exterior turns $\delta_i$ and shortest and longest side lengths $a,b$, suppose that for some $0<\theta<\pi/2$ we have $\sum_i g(\delta_i)\le g(\theta)$, where $g(u)=u^2/(\pi-u)$, and $b<a\min\{\cot(\theta/2),1+\cos\theta\}$. We then recover the multiset of side lengths paired with their unordered endpoint angles by separating the contributions of equal lengths through analytic continuation of a Laplace-transformed excursion kernel. Distinct turns determine the boundary cycle from these data. An area correction at fixed normals gives dense families of uniquely determined polygons on every noncircular slice.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

Since Kac's celebrated question \cite{Kac1966}, asking whether the Dirichlet eigenvalues of a bounded planar domain determine its shape up to Euclidean congruence, the inverse spectral problem for planar drums has revealed a sharp divide between general domains and restricted geometric classes. Let $\Kcal$ denote the space of compact convex subsets of $\R^2$ with nonempty interior, modulo Euclidean isometries including reflections. We retain scale and endow $\Kcal$ with the isometric Hausdorff distance
\[
 d_E(P,Q)=\inf_{T\in\operatorname{Isom}(\R^2)} d_H(TP,Q),
\]
where $d_H$ is the Hausdorff metric. For each $P\in\Kcal$, write $H_P=-\Delta_{P^\circ}^D$ for the Friedrichs Dirichlet Laplacian on the interior $P^\circ$, and write $P\sim Q$ when $H_P$ and $H_Q$ have identical spectra, counted with multiplicity. Our principal result addresses the global uniqueness locus
\[
 \Gcal=\{P\in\Kcal : \forall Q\in\Kcal,\ Q\sim P\ \Longrightarrow\ Q=P\}.
\]

\begin{theorem}[Generic global determination]\label{thm:generic}
The set $\Gcal$ is a dense $G_\delta$ in $\Kcal$. Moreover, for every $A_0,L_0>0$ satisfying $4\pi A_0\le L_0^2$, the intersection $\Gcal\cap\Kcal(A_0,L_0)$ is a dense $G_\delta$ in the fixed-measurement slice
\[
 \Kcal(A_0,L_0)=\{P\in\Kcal : |P|=A_0,\ \per(P)=L_0\}
\]
equipped with its relative topology.
\end{theorem}

The essential feature of Theorem~\ref{thm:generic} is the unrestricted quantifier on the competitor $Q$. Even when the reference drum is selected from a slice $\Kcal(A_0,L_0)$, no regularity, symmetry, analyticity, or vertex-count assumption is imposed on $Q$: it ranges over the entire space $\Kcal$ of planar convex bodies. Because the area $|P|$ and perimeter $\per(P)$ are determined by the Dirichlet spectrum, every spectral fiber in $\Kcal$ lies inside a single slice $\Kcal(A_0,L_0)$. The equality case $4\pi A_0=L_0^2$ consists solely of the disk of radius $L_0/(2\pi)$, while on every noncircular slice $4\pi A_0<L_0^2$ we construct dense polygonal families lying in $\Gcal$. Since $\Kcal$ is a Baire space and all polygons form a meagre subset, Theorem~\ref{thm:generic} also yields a residual family of nonpolygonal convex drums whose spectral fibers in $\Kcal$ are singletons (Corollary~\ref{cor:nonpolygon}). A separate compactness argument shows that compact subsets of $\Gcal$ can be resolved up to any fixed Hausdorff tolerance by finitely many eigenvalues (Proposition~\ref{prop:resolution}).

\subsection*{Prior work and the mathematical barriers}
For general nonconvex planar domains, Kac's question was answered in the negative by Gordon, Webb, and Wolpert \cite{GordonWebbWolpert1992}, whose counterexamples are pairs of nonconvex polygons. Within convex or smooth classes, positive results have been obtained along two distinct fronts, each encountering a structural barrier when one tries to pass to arbitrary convex competitors in $\Kcal$.

For smooth domains, Marvizi and Melrose \cite{MarviziMelrose1982} obtained spectral invariants from billiard lengths for a generic class of smooth strictly convex regions. Osgood, Phillips, and Sarnak \cite{OsgoodPhillipsSarnak1989} established $C^\infty$ compactness of planar isospectral sets using the regularized determinant of the Laplacian. Zelditch \cite{Zelditch2009} proved spectral determination within a class of simply connected real-analytic $\Z_2$-symmetric domains under genericity assumptions. In a related dynamical problem, De Simoi, Kaloshin, and Wei \cite{DeSimoiKaloshinWei2017} established rigidity under deformations preserving the length spectrum for sufficiently smooth $\Z_2$-symmetric strictly convex domains near a circle. Hezari and Zelditch \cite{HezariZelditch2022} proved that ellipses of small eccentricity are determined among all smooth domains. Watanabe studied determination by the combined Dirichlet and Neumann spectra \cite{Watanabe2000} and later obtained examples of nearly circular ovals determined by the Dirichlet spectrum alone \cite{Watanabe2002}. These results require regularity or geometric hypotheses that need not hold for a general competitor $Q\in\Kcal$. Its boundary is Lipschitz and may have infinitely many accumulating corners, straight segments, or a purely singular continuous curvature measure.

On the polygonal side, Durso \cite{Durso1988} (using the wave trace) and Grieser and Maronna \cite{GrieserMaronna2013} (using the heat corner invariant) proved that triangles are spectrally determined among triangles. Lu and Rowlett \cite{LuRowlett2016} showed that the presence of corners can be detected among piecewise smooth Lipschitz domains of fixed genus, Hezari, Lu, and Rowlett \cite{HezariLuRowlett2021} proved spectral determination within the class of non-obtuse trapezoids, and Enciso and G\'omez-Serrano \cite{EncisoGomezSerrano2022} proved that semi-regular polygons are spectrally determined among convex piecewise smooth domains with straight corners. Recently, building on heat-kernel asymptotics on curvilinear polygons \cite{NursultanovRowlettSher2025}, a preprint of Looi and Sher \cite[Proposition~3]{LooiSher2026} removed the straight-corner hypothesis of \cite{EncisoGomezSerrano2022} by showing that any convex curvilinear polygon Dirichlet isospectral to a polygon must itself be a polygon.

Passing from these polygonal results to Theorem~\ref{thm:generic} faces three genuine obstacles:
\begin{enumerate}
\item \emph{Rough convex competitors and non-commuting limits.} An arbitrary competitor $Q\in\Kcal$ need not decompose into finitely many smooth boundary arcs, so neither \cite{EncisoGomezSerrano2022} nor \cite{LooiSher2026} excludes a rough convex drum with infinitely many corners or diffuse singular curvature from sharing the spectrum of a polygon. Equally, approximating a smooth body $K$ by polygons $V_N\to K$ does not by itself determine $K$: continuity of $T_{V_N}(t)\to T_K(t)$ at fixed $t>0$ fails to commute with the short-time limit $t\downarrow0$ needed to extract polygonal geometry.
\item \emph{Insufficiency of algebraic heat invariants and adjacent-side interference.} By the classical expansion of van den Berg and Srisatkunarajah \cite[Theorem~1]{vandenBergSrisatkunarajah1988}, the small-time heat trace of a polygon supplies only three numbers---area, perimeter, and a sum of angle reciprocals---far short of the $2N-3$ parameters of an $N$-gon for $N\ge 4$ and blind to vertex order. Edge lengths sit inside the exponentially small remainder. As a Brownian loop grows, it can delete two adjacent sides simultaneously; once that happens, the geometric area defect ceases to decompose additively over individual sides (see Proposition~\ref{prop:adjacent-counter}).
\item \emph{Coincident side lengths and boundary assembly.} Even within the single-edge exponential regime, multiple sides may share the same length $\ell$. Their leading exponential terms at scale $e^{-\ell^2/t}$ merge into a single scalar amplitude, scrambling the endpoint angles attached to those edges. Recovering the unordered side-angle pairs then still leaves the combinatorial problem of assembling them into a single boundary cycle.
\end{enumerate}

\subsection*{Brownian erosion and the two main technical theorems}
Our entry point is an exact geometric identity for the heat trace $T_P(t)=\Tr e^{-tH_P}$. Let $B$ be a standard planar Brownian bridge on $[0,1]$ from $0$ to $0$, whose two coordinates are independent one-dimensional Brownian bridges of covariance $\min(u,v)-uv$, and let $H=\conv B([0,1])$ be the convex hull of its path. For every $P\in\Kcal$ and $s=\sqrt{2t}$, the Brownian bridge representation of the killed diagonal heat kernel gives
\begin{equation}\label{eq:bridge-intro}
 4\pi t\,T_P(t)=\EE|P\ominus sH|, \qquad P\ominus K=\{x\in\R^2 : x+K\subseteq P\}.
\end{equation}
For a compact convex set $P\in\Kcal$, write $A=|P|$, $L=\per(P)$, and $p=h_P$ for its support function on $S^1=\R/(2\pi\Z)$. The distributional surface area measure $S_p=p''+p$ is the pushforward of boundary arclength under the outer unit normal. Each corner of $P$ corresponds to an open interval in $S^1\setminus\supp S_p$ whose angular width $\delta\in(0,\pi)$ is the exterior \emph{turn} at that vertex (so the interior angle is $\pi-\delta$), and $\sum_i\delta_i\le 2\pi$.

Comparing $|P\ominus sH|$ with the quadratic area functional $Q(p-s\widetilde h)$ formed by subtracting support values restricted to $\Sigma=\supp S_p$ reveals a nonnegative geometric defect $\Delta_s\ge 0$ for small loops. This defect yields a complete small-time characterization of finite polygons inside $\Kcal$.

\begin{theorem}[Spectral recognition of polygons]\label{thm:polygon}
For every $P\in\Kcal$,
\begin{equation}\label{eq:heat-general}
 T_P(t)=\frac{A}{4\pi t}-\frac{L}{8\sqrt{\pi t}}+c_P+o(1)
 \qquad (t\downarrow0),
\end{equation}
where
\[
 c_P=\frac{1}{6}+\frac{1}{24\pi}\sum_i g(\delta_i),
 \qquad g(u)=\frac{u^2}{\pi-u},
\]
summing over all corners of $P$ (at most countably many). Set
\[
 E_P(t)=4\pi t\,T_P(t)-A+\tfrac12 L\sqrt{\pi t}-4\pi t\,c_P.
\]
If $P$ is a polygon, then $E_P(t)=O(e^{-c/t})$ as $t\downarrow0$ for some $c>0$. If $P$ is not a polygon, then $E_P(t)>0$ for all sufficiently small $t$ and $\lim_{t\downarrow0} t\log E_P(t)=0$.
\end{theorem}

Theorem~\ref{thm:polygon} removes the first barrier completely: any body $Q\in\Kcal$ isospectral to a polygon must itself be a polygon, without any piecewise smoothness hypothesis. It works because a polygon has finite normal support $\Sigma$ with a positive shortest side, so small Brownian loops leave $S_p - sS_{\widetilde h}\ge 0$ and produce zero defect; by contrast, when $\Sigma$ is infinite, $S_p$ carries directions of arbitrarily small mass, allowing a bridge loop along a tiny perpendicular segment to violate support convexity at arbitrarily small large-deviation action.

Moreover, although $(A,L,c_P)$ carries no vertex ordering, the corner constant $c_P$ imposes a uniform upper bound on every turn of \emph{any} isospectral polygon through the monotonicity of $g$. When $c_P$ is sufficiently close to $1/6$ and the side lengths of $P$ are comparable, every edge lies below the geometric threshold at which two adjacent constraints can vanish together.

\begin{theorem}[Endpoint data and polygonal determination]\label{thm:endpoint}
Let $P$ be a convex polygon with shortest and longest side lengths $a$ and $b$. Suppose there exists $\theta\in(0,\pi/2)$ such that
\begin{equation}\label{eq:criterion}
 24\pi\bigl(c_P-\tfrac16\bigr)\le g(\theta),
 \qquad
 b<a\,c(\theta),
 \qquad
 c(\theta)=\min\{\cot(\theta/2),\,1+\cos\theta\}.
\end{equation}
Then the Dirichlet spectrum of $P$ uniquely determines the multiset $\{(\ell,\{\alpha,\beta\})\}$ of side lengths together with their two unordered interior endpoint angles, counted with multiplicity. If, in addition, the turns of $P$ are pairwise distinct, then $P\in\Gcal$.
\end{theorem}

Let us indicate briefly how Theorems~\ref{thm:endpoint} and~\ref{thm:generic} overcome the remaining barriers. Under \eqref{eq:criterion}, both $P$ and any isospectral competitor $Q$ (already known to be a polygon by Theorem~\ref{thm:polygon}) have all turns at most $\theta$ and share the same shortest side $a$ via $a^2=-\lim_{t\downarrow0}t\log E_P(t)$. Consequently, both share the common cutoff $d=a\,c(\theta)>b$ below which adjacent losses cannot occur, reducing $E_P(t)$ up to $O(e^{-r^2/t})$ ($r<d$) to an independent sum of single-edge functionals $D_{\ell_i,\alpha_i,\beta_i}(t)$.

To unmix coincident lengths $\ell<d$, we pass to the Laplace-type transform
\[
 \Fcal_{\ell,\alpha,\beta}(k)=\int_0^\infty e^{-k^2t}\frac{D_{\ell,\alpha,\beta}(t)}{4\pi t^2}\dd t,
\]
which converts translational area into the loop measure of planar Brownian paths hitting both angled rays extending the sides adjacent to an edge of length $\ell$. Factoring these excursions across vertical lines erected at the endpoints reduces the leading $j=1$ round trip to a double integral $I_{\alpha\beta}(k\ell)$ whose integrand splits into explicit strip Poisson kernels $K_\alpha(u,v)K_\beta(u,v)$. Via a Mellin--Laplace change of variables, $I_{\alpha\beta}(\lambda)$ transforms to a one-dimensional convolution $G_{\alpha\beta}(x)$ of weighted angle profiles. The continued profiles $f_\alpha$ have simple poles at $a_\alpha=\log\sin\alpha$. These poles induce different endpoint singularities in the convolutions for diagonal pairs ($h^{-3/2}$) and mixed pairs ($h^{-1/2}$), allowing us to recover every angle paired with $\alpha$. Exhaustion of the perimeter $L$ forces the recovered multiset on $Q$ to be complete, and distinctness of turns ensures that the incidence graph forms a unique cycle. Finally, inside every noncircular slice $\Kcal(A_0,L_0)$, smooth strictly convex approximation followed by an exact quadratic area correction along prescribed normals produces dense families satisfying \eqref{eq:criterion} with distinct turns, and Blaschke compactness converts density into the dense $G_\delta$ statement of Theorem~\ref{thm:generic}.

\medskip\noindent\textbf{Organization of the paper.}
Section~\ref{sec:erosion} proves the Brownian-bridge identity \eqref{eq:bridge-intro}, analyzes the support-function defect, and establishes Theorem~\ref{thm:polygon}. Section~\ref{sec:singles} isolates the single-edge regime below the adjacent-loss threshold $a\,c(\theta)$ and extracts the shortest side length. Section~\ref{sec:scattering} decomposes $\Fcal_{\ell,\alpha,\beta}(k)$ into ray-to-ray first-hit kernels and derives its high-frequency asymptotic kernel via strip harmonicity. Section~\ref{sec:separation} proves linear independence of the resulting angle-pair expansions at a common length and completes the proof of Theorem~\ref{thm:endpoint}. Section~\ref{sec:density} constructs dense uniquely determined polygons on every slice $\Kcal(A_0,L_0)$, deduces Theorem~\ref{thm:generic}, and establishes finite-spectrum stability on compact subsets of $\Gcal$. Section~\ref{sec:limits} records the obstructions behind adjacent-constraint coupling, repeated turn labels, and fixed smooth drums. Throughout, $C$ and $c$ denote positive constants that may change from line to line.

\medskip\noindent\textbf{AI Statement.}
The author began exploring this problem with AI assistance in July 2026, initially constructing several auxiliary objects and exploratory approaches that did not yield satisfactory results. After returning to the problem in mid-November 2026, the author worked primarily with GPT-6.2 on the main mathematical advances and core arguments of this paper. GPT-6.3 was not used in obtaining these results. Gemini 4 Neon was used for language polishing and expository refinement of the manuscript. The manuscript text was generated primarily by AI. AI also assisted with the pre-submission review and revisions. The author has checked and understood parts of the mathematical argument and assumes sole responsibility for the content of the paper.

\medskip\noindent\textbf{Acknowledgments.}
The author is deeply grateful to Zuoqin Wang, in whose 2016 Riemannian geometry course this planar convex inverse spectral problem was mentioned and brought to the author's attention. Part of the underlying viewpoint---envisioning an attack on a portion of the problem through Brownian motion expansions combined with positivity and biharmonic considerations---already began to take shape at that time. The author also warmly thanks Xi-Nan Ma for teaching him the Brownian motion expansion techniques that underlie this line of thought.

\section{Brownian erosion and recognition of polygons}\label{sec:erosion}

We begin by deriving the Brownian-bridge area representation \eqref{eq:bridge-intro} and relating it to support functions on the circle $S^1=\R/(2\pi\Z)$. All integrals over $S^1$ without explicit limits are taken over $\R/(2\pi\Z)$.

\begin{lemma}[Brownian-bridge trace identity]\label{lem:bridge-trace}
Let $B$ be a standard planar Brownian bridge on $[0,1]$ from $0$ to $0$, with independent coordinates of covariance $\min(u,v)-uv$, and set $H=\conv B([0,1])$. For every $P\in\Kcal$ and $t>0$, with $s=\sqrt{2t}$,
\begin{equation}\label{eq:bridge-area}
 4\pi t\,T_P(t)=\EE|P\ominus sH|.
\end{equation}
\end{lemma}

\begin{proof}
Because $H_P=-\Delta_{P^\circ}^D$ corresponds to the generator $\Delta$, the free diagonal heat kernel on $\R^2$ is $(4\pi t)^{-1}$, and the Brownian scaling matching $\Delta$ at time $t$ is $s=\sqrt{2t}$. Choose an increasing sequence of smooth convex domains $U_m\Subset P^\circ$ with $\bigcup_{m\ge1} U_m=P^\circ$ (for instance, smoothing inner dilations of $P^\circ$ about an interior point). By the min--max principle and density of $C_c^\infty(P^\circ)$ in $H_0^1(P^\circ)$, the Dirichlet eigenvalues satisfy $\lambda_j(U_m)\downarrow\lambda_j(P^\circ)$ for every $j\ge1$, so monotone convergence gives $T_{U_m}(t)\uparrow T_P(t)$.

On each smooth domain $U_m$, conditioning planar Brownian motion at time $t$ on returning to its starting point $x\in U_m$ yields the killed diagonal heat kernel $(4\pi t)^{-1}\PP\bigl(x+sB([0,1])\subset U_m\bigr)$ \cite{MortersPeres2010}, as in \cite[Eq.~(1.5)]{vandenBergSrisatkunarajah1988}. Since $x+sB([0,1])$ is compact and $U_m$ are open and nested, the indicator $\mathbf{1}_{\{x+sB([0,1])\subset U_m\}}$ increases monotonically to $\mathbf{1}_{\{x+sB([0,1])\subset P^\circ\}}$. By Tonelli's theorem and convexity of $P^\circ$,
\[
 4\pi t\,T_P(t) = \EE\bigl|\{x\in\R^2 : x+sH\subset P^\circ\}\bigr|.
\]
If $x+sH\subset P^\circ$, compactness of $sH$ yields $\delta>0$ such that $B(x,\delta)+sH\subset P^\circ\subset P$, so $x\in\operatorname{int}(P\ominus sH)$. Conversely, if $B(x,\delta)\subset P\ominus sH$, then $y+B(0,\delta)\subset P$ for every $y\in x+sH$, giving $x+sH\subset P^\circ$. Thus $\{x : x+sH\subset P^\circ\}=\operatorname{int}(P\ominus sH)$. Since $P\ominus sH$ is compact and convex, its boundary has planar area zero (and if its interior is empty, it lies on a line and has area zero), whence $|\operatorname{int}(P\ominus sH)|=|P\ominus sH|$.
\end{proof}

\subsection{Support-function defect of an erosion}\label{subsec:defect}
For a compact convex set $K\subset\R^2$, write $n_\theta=(\cos\theta,\sin\theta)$ and $h_K(\theta)=\max_{x\in K}x\cdot n_\theta$. Every support function is Lipschitz on $S^1$. For any Lipschitz function $f:S^1\to\R$, define the quadratic area form
\[
 Q(f)=\frac12\int_{S^1}\bigl(f(\theta)^2-f'(\theta)^2\bigr)\dd\theta.
\]
Recall the standard planar support-function identities \cite{Schneider2014}: for $p=h_P$, the distributional derivative $S_p=p''+p$ is a nonnegative finite Borel measure on $S^1$ equal to the pushforward of boundary arclength under the outer unit normal, and $Q(p)=|P|$. Conversely, a continuous $2\pi$-periodic function $f$ is the support function of a nonempty compact convex set precisely when $S_f=f''+f\ge 0$ distributionally; in that case $S_f$ is a finite nonnegative measure, $f'\in BV(S^1)\subset L^\infty(S^1)$, and $Q(f)$ equals the area of that convex set (including segments and singletons, which have area zero).

For any compact convex $K\subset\R^2$, set $k=h_K$, $f=p-k$, and define the \emph{erosion defect}
\[
 \Delta(P,K)=|P\ominus K|-Q(f).
\]
The next lemma identifies $\Delta(P,K)$ as an explicit $H^1$ energy on the open intervals where $h_{P\ominus K}$ falls strictly below $p-k$.

\begin{lemma}[Support-function defect formula]\label{lem:defect}
Let $P,K\subset\R^2$ be compact convex sets such that $D=P\ominus K$ has nonempty interior, and set $q=h_D$, $f=p-k$, and $r=f-q$. Then $r\ge 0$, $r\,S_q=0$, and
\begin{equation}\label{eq:defect}
 \Delta(P,K)=\frac12\int (r'^2-r^2)\dd\theta=\frac12\int r\dd(S_k-S_p).
\end{equation}
Moreover, if $a\D\subseteq P\subseteq b\D$ for the closed unit disk $\D$, and $0\in K\subseteq\varepsilon\D$ with $\varepsilon<a/2$, then there exist constants $c,C>0$ depending only on $a$ and $b$ such that
\begin{equation}\label{eq:defect-control}
 c\|r\|_{H^1}^2\le \Delta(P,K)\le \pi\varepsilon\|r\|_\infty,
 \qquad \|r\|_{H^1}\le C\varepsilon,
\end{equation}
and $\Delta(P,K)=0$ if and only if $f$ is a support function.
\end{lemma}

\begin{proof}
By definition, $D=\bigcap_{\theta\in S^1}\{x : x\cdot n_\theta\le f(\theta)\}$, so $q\le f$ and $r\ge 0$. Let $x\in\partial D$ be a regular boundary point, meaning $D$ has a unique outer unit normal $n_{\theta_0}$ at $x$. Since $f$ is continuous on $S^1$, if $x\cdot n_\theta<f(\theta)$ held for all $\theta\in S^1$, compactness would place a neighborhood of $x$ inside $D$, contradicting $x\in\partial D$. Hence $x\cdot n_\theta=f(\theta)$ for at least one $\theta$; every such $n_\theta$ is an outer normal to $D$ at $x$, forcing $\theta=\theta_0$ and hence $q(\theta_0)=x\cdot n_{\theta_0}=f(\theta_0)$, i.e., $r(\theta_0)=0$. Because the non-regular boundary points of a convex body in $\R^2$ are countable and carry zero arclength, $S_q$ is concentrated on the normals at regular boundary points. Thus $r\,S_q=0$.

Since $r$ is Lipschitz and $q',r'\in BV(S^1)$, expanding $Q(q+r)$ and integrating by parts against $S_q=q''+q$ using $\int r\dd S_q=0$ yields
\[
 |D|-Q(f)=Q(q)-Q(q+r)=-\int (qr-q'r')\dd\theta - \frac12\int (r^2-r'^2)\dd\theta
 =\frac12\int (r'^2-r^2)\dd\theta.
\]
Similarly, since $S_r=S_p-S_k-S_q$ and $\int r\dd S_q=0$, integrating $\int r'^2\dd\theta$ by parts gives
\[
 \frac12\int (r'^2-r^2)\dd\theta = -\frac12\int r\dd S_r = \frac12\int r\dd(S_k-S_p),
\]
proving \eqref{eq:defect}.

Now assume $a\D\subseteq P\subseteq b\D$ and $0\in K\subseteq\varepsilon\D$ with $\varepsilon<a/2$. Then $(a/2)\D\subseteq D\subseteq b\D$. On each connected component $I$ of the open set $\{r>0\}$, we have $S_q=0$ since $r\,S_q=0$, so $q''+q=0$ on $I$. Hence $q(\theta)=x_I\cdot n_\theta$ on $I$ for a single vertex $x_I\in D$. For every $\theta\in I$, $a/2\le q(\theta)=x_I\cdot n_\theta\le |x_I|\le b$, which forces $|x_I\cdot n_\theta - 0|\ge a/2$ throughout $I$ and therefore $|I|\le 2\arccos(a/(2b))<\pi$. On each such component $I$, the first Dirichlet eigenvalue of $-\dd^2/\dd\theta^2$ is $(\pi/|I|)^2>1$, so the one-dimensional Dirichlet Poincar\'e inequality yields $\int_I (r'^2-r^2)\dd\theta \ge c_1\|r\|_{H^1(I)}^2$ with $c_1>0$ depending only on $a,b$. Summing over the components of $\{r>0\}$ and noting that $r'=0$ a.e.\ on $\{r=0\}$ gives the lower bound in \eqref{eq:defect-control}.

For the upper bound, $r\ge 0$ and $S_p\ge 0$ give $\Delta(P,K)\le\frac12\int r\dd S_k\le \frac12\|r\|_\infty S_k(S^1)$. Since $k\le \varepsilon$, $S_k(S^1)=\int_{S^1}k\dd\theta\le 2\pi\varepsilon$, giving $\Delta(P,K)\le \pi\varepsilon\|r\|_\infty$. Because $S_q(S^1)=\per(D)>0$ and $r\,S_q=0$, $r$ vanishes at some point of $S^1$, so $\|r\|_\infty\le \sqrt{2\pi}\|r'\|_{L^2}\le \sqrt{2\pi}\|r\|_{H^1}$; combining this with \eqref{eq:defect-control} yields $\|r\|_{H^1}\le C\varepsilon$. Finally, if $f$ is a support function, then its half-planes define the convex body with support $f$, so $q=f$, $r=0$, and $\Delta(P,K)=0$; conversely, $\Delta(P,K)=0$ forces $r=0$ by \eqref{eq:defect-control}, so $f=q$ is a support function.
\end{proof}

Figure~\ref{fig:erosion-defect} illustrates the geometry of Lemma~\ref{lem:defect} for $P=2\D$ and $K=[-1,1]\times\{0\}$.

\begin{figure}[htbp]
\centering
\begin{minipage}[t]{.435\linewidth}
\centering\small\bfseries\color{inknavy} (a) Admissible centers\par\vspace{4pt}\normalfont
\begin{tikzpicture}[mechanism,x=.95cm,y=.95cm]
\path[use as bounding box] (-2.95,-2.48) rectangle (2.95,3.12);
\pgfmathsetmacro{\yy}{sqrt(3)}
\draw[domainline,fill=inknavy!5] (0,0) circle (2);
\draw[secondaryline,fill=inkteal!13] (0,\yy)
 arc[start angle=120,end angle=240,radius=2]
 arc[start angle=-60,end angle=60,radius=2] -- cycle;
\draw[inkslate,densely dotted] (0,0)--(1,\yy) (0,0)--(-1,\yy);
\draw[accentline,line width=1.85pt] (-1,\yy)--(1,\yy);
\fill[inkrust] (-1,\yy) circle (1.9pt) (1,\yy) circle (1.9pt);
\fill[inkteal] (0,\yy) circle (2pt);
\draw[inkteal,-{Stealth[length=2mm]}] (0,\yy)--++(120:1.04) node[above left] {$n_{\beta}$};
\draw[inkteal,-{Stealth[length=2mm]}] (0,\yy)--++(60:1.04) node[above right] {$n_{\alpha}$};
\draw[inkteal] (.3,{\yy+.519615}) arc[start angle=60,end angle=120,radius=.6];
\node[inkteal] at (0,2.53) {$I$};
\node[inknavy] at (-1.58,-.6) {$P$};
\node[inkteal] at (0,-.49) {$D$};
\node[inkrust,anchor=west] at (1.17,1.92) {$x_I+K$};
\node[inkteal,anchor=north] at (0,\yy-.12) {$x_I$};
\fill[inkslate] (0,0) circle (1.3pt);
\end{tikzpicture}
\end{minipage}
\hfill
\begin{minipage}[t]{.54\linewidth}
\centering\small\bfseries\color{inknavy}(b) The same normal interval\par\vspace{4pt}\normalfont
\begin{tikzpicture}[mechanism,x=.96cm,y=.95cm]
\path[use as bounding box] (-.76,-1.05) rectangle (7.32,4.55);
\draw[axisline] (0,0)--(6.53,0) node[right] {$\theta$};
\draw[axisline] (0,0)--(0,4.32);
\foreach \y/\v in {0/1.2,1/1.4,2/1.6,3/1.8,4/2.0}{
 \draw[inkslate] (-.08,\y)--(0,\y) node[left=2pt] {$\v$};
 \draw[softgrid,very thin] (.04,\y)--(6,\y);}
\foreach \x/\lab in {1/\alpha,5/\beta}{
 \draw[inkslate,densely dotted] (\x,0)--(\x,4.12);
 \node[below] at (\x,0) {$\lab$};}
\node[below] at (3,0) {$\pi/2$};
\draw[inkslate,<->] (1,-.62)--(5,-.62) node[midway,fill=white] {$I$};
\fill[inkrust!16] plot[domain=1:5,samples=101] (\x,{4-5*abs(cos(45+15*\x))}) --
 plot[domain=5:1,samples=101] (\x,{5*sqrt(3)*sin(45+15*\x)-6}) -- cycle;
\draw[domainline] (0,4)--(6,4) node[above left] {$p$};
\draw[secondaryline] plot[domain=0:1,samples=40] (\x,{4-5*cos(45+15*\x)}) --
 plot[domain=1:5,samples=101] (\x,{5*sqrt(3)*sin(45+15*\x)-6}) --
 plot[domain=5:6,samples=40] (\x,{4+5*cos(45+15*\x)});
\draw[accentline,dashed] plot[domain=1:5,samples=101] (\x,{4-5*abs(cos(45+15*\x))});
\node[inkrust,anchor=south west] at (3.98,3) {$f=p-h_K$};
\node[inkteal] at (3,2.24) {$q=h_D$};
\draw[inkrust,<->,line width=.7pt] (3,2.69)--(3,3.97) node[midway,right=1pt] {$r$};
\end{tikzpicture}
\end{minipage}
\caption{Geometry of Lemma~\ref{lem:defect} for $P=2\D$ and $K=[-1,1]\times\{0\}$. At the top vertex $x_I=(0,\sqrt{3})$ of the lens $D=P\ominus K$, both endpoints of $x_I+K$ meet $\partial P$. On the normal interval $I=(\pi/3,2\pi/3)$, the actual support $q=\sqrt{3}\sin\theta$ falls below the formal difference $f=2-|\cos\theta|$, leaving the shaded defect $r$ in \eqref{eq:defect}; outside $I$ near the interval, $q$ and $f$ coincide.}
\label{fig:erosion-defect}
\end{figure}

\subsection{Normal support and interpolation across corner gaps}\label{subsec:normals}
Put $\Sigma=\supp S_p\subseteq S^1$. For a polygon, $\Sigma$ is precisely the finite set of side outer normals. In general, complementary open arcs of $\Sigma$ correspond to corners of $P$, and only the constraints in $\Sigma$ govern any erosion $P\ominus K$.

\begin{lemma}[Constraint reduction to $\Sigma$]\label{lem:normal-restriction}
Suppose $a\D\subseteq P\subseteq b\D$. Each connected component $(u,v)$ of $S^1\setminus\Sigma$ is the interior of the normal cone at a corner of $P$ and has length $v-u\le \gamma:=2\arccos(a/b)<\pi$. For any compact convex $K\subset\R^2$, define the circumscribed set
\[
 W_\Sigma(K)=\bigcap_{\theta\in\Sigma}\{x\in\R^2 : x\cdot n_\theta\le h_K(\theta)\}.
\]
Then:
\begin{enumerate}
\item[\textup{(a)}] $W_\Sigma(K)$ is bounded, with $h_{W_\Sigma(K)}=h_K$ on $\Sigma$, and on every complementary gap $(u,v)$ of $S^1\setminus\Sigma$,
\begin{equation}\label{eq:gap-interp}
 h_{W_\Sigma(K)}(\theta)=\frac{\sin(v-\theta)h_K(u)+\sin(\theta-u)h_K(v)}{\sin(v-u)}.
\end{equation}
\item[\textup{(b)}] If $K\subseteq R\D$, then $W_\Sigma(K)\subseteq R\sec(\gamma/2)\D$; moreover, $W_\Sigma$ is $\sec(\gamma/2)$-Lipschitz in the Hausdorff metric and $W_\Sigma(P)=P$.
\item[\textup{(c)}] For all $s>0$ and $H=\conv B([0,1])$, setting $\widetilde h=h_{W_\Sigma(H)}$, we have
\begin{equation}\label{eq:erosion-equiv}
 P\ominus sH = P\ominus sW_\Sigma(H), \qquad \Delta_s := |P\ominus sH|-Q(p-s\widetilde h)=\Delta\bigl(P,sW_\Sigma(H)\bigr).
\end{equation}
Whenever $P\ominus sH$ has interior, $p$, $\widetilde h$, $q=h_{P\ominus sH}$, and $r=p-s\widetilde h-q$ all satisfy the sine interpolation rule \eqref{eq:gap-interp} on every gap $(u,v)$ of $S^1\setminus\Sigma$.
\end{enumerate}
\end{lemma}

\begin{proof}
On any open gap $(u,v)$ of $S^1\setminus\Sigma$, we have $p''+p=0$, so the vector $x=p\,n_\theta+p'\,\partial_\theta n_\theta$ is constant on $(u,v)$ (as $(p\,n_\theta+p'\,\partial_\theta n_\theta)'=(p''+p)\,\partial_\theta n_\theta=0$). For every $\theta_0\in(u,v)$, differentiating $y\cdot n_\theta\le p(\theta)$ at $\theta_0$ for any support point $y\in P$ satisfying $y\cdot n_{\theta_0}=p(\theta_0)$ forces $y\cdot\partial_\theta n_{\theta_0}=p'(\theta_0)$ and hence $y=x$. Thus every direction in $(u,v)$ supports $P$ at the same vertex $x$, so $(u,v)$ is the interior of the normal cone at $x$. Because $a\D\subseteq P\subseteq b\D$, we have $x\cdot n_\theta\ge a$ and $|x|\le b$, giving $v-u\le \gamma=2\arccos(a/b)<\pi$.

For (a), observe first that for any $\theta\in(u,v)$, decomposing $n_\theta$ on the basis $\{n_u,n_v\}$ gives
\begin{equation}\label{eq:positive-weights}
 n_\theta = \frac{\sin(v-\theta)}{\sin(v-u)}\,n_u + \frac{\sin(\theta-u)}{\sin(v-u)}\,n_v,
\end{equation}
with both coefficients nonnegative since $0<v-u\le\gamma<\pi$, and their sum bounded by $\sec((v-u)/2)\le\sec(\gamma/2)$. Taking inner products with $x\in W_\Sigma(K)$ shows that $W_\Sigma(K)$ is bounded, that $K\subseteq R\D$ implies $W_\Sigma(K)\subseteq R\sec(\gamma/2)\D$, and that $h_{W_\Sigma(K)}(\theta)$ is bounded above by the right-hand side of \eqref{eq:gap-interp}. Furthermore, $K\subseteq W_\Sigma(K)$ by definition, while $x\cdot n_\theta\le h_K(\theta)$ for all $\theta\in\Sigma$, so $h_{W_\Sigma(K)}=h_K$ on $\Sigma$.

If $K$ has nonempty interior, then $W_\Sigma(K)$ has interior, and the regular-point argument in Lemma~\ref{lem:defect} applied to the defining constraints $\Sigma$ of $W_\Sigma(K)$ forces $\supp S_{h_{W_\Sigma(K)}}\subseteq\Sigma$. Hence $h_{W_\Sigma(K)}''+h_{W_\Sigma(K)}=0$ on $(u,v)$, and matching the boundary values at $u,v\in\Sigma$ yields \eqref{eq:gap-interp}. For a general compact convex $K$, apply this first to $K_\epsilon=K+\epsilon\D$ ($\epsilon>0$), which has nonempty interior. As $\epsilon\downarrow 0$, the compact convex sets $W_\Sigma(K_\epsilon)$ decrease nestedly to $\bigcap_{\epsilon>0}W_\Sigma(K_\epsilon)=W_\Sigma(K)$, so $h_{W_\Sigma(K_\epsilon)}\to h_{W_\Sigma(K)}$ uniformly on $S^1$, establishing \eqref{eq:gap-interp} in full generality.

For (b), $d_H(K_1,K_2)=\|h_{K_1}-h_{K_2}\|_\infty$ together with \eqref{eq:gap-interp} and the weight bound $\sec((v-u)/2)\le\sec(\gamma/2)$ gives $\|h_{W_\Sigma(K_1)}-h_{W_\Sigma(K_2)}\|_\infty\le\sec(\gamma/2)\|h_{K_1}-h_{K_2}\|_\infty$. Applying \eqref{eq:gap-interp} to $P$ confirms $h_{W_\Sigma(P)}=p$, so $W_\Sigma(P)=P$.

For (c), $P\ominus sW_\Sigma(H)\subseteq P\ominus sH$ since $H\subseteq W_\Sigma(H)$. Conversely, if $x+sH\subseteq P$, then for every $\theta\in\Sigma$, $x\cdot n_\theta + s\widetilde h(\theta)=x\cdot n_\theta+s h_H(\theta)\le p(\theta)$; by \eqref{eq:positive-weights}, the same inequality extends from $\Sigma$ to all $\theta\in S^1$, so $x+sW_\Sigma(H)\subseteq P$. This gives both identities in \eqref{eq:erosion-equiv}. Whenever $D=P\ominus sH$ has interior, $D=\bigcap_{\theta\in\Sigma}\{x : x\cdot n_\theta\le p(\theta)-s\widetilde h(\theta)\}$, so $\supp S_q\subseteq\Sigma$ and $q$ satisfies \eqref{eq:gap-interp} on every gap, as do $p$, $\widetilde h$, and $r=p-s\widetilde h-q$.
\end{proof}

\subsection{Heat-trace invariants and the corner constant}\label{subsec:heat-invariants}
Next we show that the expected quadratic area $\EE Q(p-s\widetilde h)$ recovers the exact first three terms of \eqref{eq:heat-general}, while the defect expectation $\EE\Delta_s$ is $o(s^2)$ even when $S_p$ carries an arbitrary singular continuous part.

\begin{proposition}[Three-term expansion and corner formula]\label{prop:three-terms}
Let $P\in\Kcal$ and $\Sigma=\supp S_p$. With $s=\sqrt{2t}$ and $\widetilde h=h_{W_\Sigma(H)}$,
\begin{equation}\label{eq:quadratic}
 \EE Q(p-s\widetilde h)=A(P)-s\sqrt{\frac{\pi}{8}}\,L(P)+s^2\,\EE|W_\Sigma(H)|.
\end{equation}
Moreover, $\EE\Delta_s=o(s^2)$ as $s\downarrow0$, and hence \eqref{eq:heat-general} holds with
\begin{equation}\label{eq:defect-mean}
 c_P=\frac{\EE|W_\Sigma(H)|}{2\pi}=\frac16+\frac1{24\pi}\sum_i g(\delta_i), \qquad E_P(t)=\EE\Delta_s.
\end{equation}
\end{proposition}

\begin{proof}
Write $R=\sup_{0\le u\le 1}|B(u)|$. For a one-dimensional Brownian bridge $B_1$, the reflection principle gives $\PP(\max B_1>x)=e^{-2x^2}$ for $x>0$ \cite{MortersPeres2010}, so $\EE[\max B_1]=\int_0^\infty e^{-2x^2}\dd x=\sqrt{\pi/8}$ and $R$ has a Gaussian tail: since $|B(u)|>x$ implies $\max(|B_1(u)|,|B_2(u)|)>x/\sqrt{2}$, we have $\PP(R>x)\le 4e^{-x^2}$ for all $x>0$.

Expanding $Q(p-s\widetilde h)$ by polarization and integrating by parts against $S_p$ gives
\[
 Q(p-s\widetilde h)=Q(p)-s\int_{S^1}\widetilde h\dd S_p+s^2 Q(\widetilde h)=A(P)-s\int_{S^1}h_H\dd S_p+s^2|W_\Sigma(H)|,
\]
since $\widetilde h=h_H$ on $\Sigma=\supp S_p$. By isotropy of $B$, $h_H(\theta)=\max_{0\le u\le 1} B(u)\cdot n_\theta\stackrel{d}{=}\max B_1$ for each $\theta\in S^1$, so Tonelli's theorem yields \eqref{eq:quadratic}.

Translate $P$ so that $a\D\subseteq P\subseteq b\D$ for some $0<a\le b$. Fix a sample of $H$ and let $s\downarrow 0$. Since $0\in W_\Sigma(H)\subseteq R\sec(\gamma/2)\D$ by Lemma~\ref{lem:normal-restriction}(b), once $sR\sec(\gamma/2)<a/2$ Lemma~\ref{lem:defect} applies to $K=sW_\Sigma(H)$ and gives $\|r/s\|_{H^1}\le C R$ together with
\[
 0\le \int_{S^1}\frac{r}{s}\dd S_p \le s\int_{S^1}\frac{r}{s}\dd S_{\widetilde h} \le 2\pi R\sec(\gamma/2)\,s\,\Bigl\|\frac{r}{s}\Bigr\|_\infty \longrightarrow 0
\]
as $s\downarrow 0$. Every subsequential uniform limit of $r/s$ in $C(S^1)$ is nonnegative and therefore vanishes everywhere on $\Sigma=\supp S_p$. By Lemma~\ref{lem:normal-restriction}(c), every $r/s$ obeys the sine interpolation rule \eqref{eq:gap-interp} on each gap of $S^1\setminus\Sigma$, so any uniform subsequential limit vanishes on all of $S^1$. Compactness of bounded subsets of $H^1(S^1)$ in $C(S^1)$ yields $\|r/s\|_\infty\to 0$, and hence $\Delta_s/s^2\to 0$ pointwise by \eqref{eq:defect-control}.

For $sR\le c'_P:=a/(3\sec(\gamma/2))$, \eqref{eq:defect-control} gives $0\le\Delta_s/s^2\le C R^2$. For arbitrary paths, $0\le |P\ominus sH|\le A(P)$ and $|Q(p-s\widetilde h)|\le C(1+s^2 R^2)$ (using $\|\widetilde h\|_{H^1}\le C R$, since $S_{\widetilde h}(S^1)\le C R$ bounds the variation of $\widetilde h'$), so $|\Delta_s|\le C(1+s^2 R^2)$ everywhere. Splitting the expectation at $sR\le c'_P$ and using the Gaussian tail $\PP(sR>c'_P)\le 4e^{-(c'_P)^2/s^2}$ together with dominated convergence gives $\EE\Delta_s=o(s^2)$. Dividing \eqref{eq:bridge-area} by $4\pi t=2\pi s^2$ and combining with \eqref{eq:quadratic} establishes \eqref{eq:heat-general} with $c_P=\EE|W_\Sigma(H)|/(2\pi)$ and $E_P(t)=\EE\Delta_s$.

To evaluate $c_P$ in terms of the corner turns $\delta_i$, we invoke one classical polygonal formula: for any convex polygon with interior angles $\omega_i=\pi-\beta_i$, \cite[Theorem~1]{vandenBergSrisatkunarajah1988} gives
\[
 c=\sum_i\frac{\pi^2-\omega_i^2}{24\pi\omega_i}
 =\sum_i\left(\frac{\beta_i}{12\pi}+\frac{\beta_i^2}{24\pi(\pi-\beta_i)}\right)
 =\frac16+\frac{1}{24\pi}\sum_i g(\beta_i),
\]
since $\sum_i\beta_i=2\pi$. Choose nested finite subsets $\Sigma_1\subset\Sigma_2\subset\cdots\subseteq\Sigma$ whose union is dense in $\Sigma$, starting with $\Sigma_1$ enclosing a bounded polygon (possible because all gaps of $S^1\setminus\Sigma$ have length at most $\gamma<\pi$, so $0\in\operatorname{int}\conv\{n_\theta:\theta\in\Sigma\}$ and finitely many points of $\Sigma$ already contain $0$ in the interior of their convex hull). For each $n$, $W_{\Sigma_n}(\D)$ is a convex polygon with normal support $\Sigma_n$: every chosen normal $\theta\in\Sigma_n$ defines a genuine side because its tangent line meets $\D$ at the unique point $n_\theta$. Applying $c_{P}=\EE|W_\Sigma(H)|/(2\pi)$ to $W_{\Sigma_n}(\D)$ gives
\[
 \frac{\EE|W_{\Sigma_n}(H)|}{2\pi} = \frac16+\frac{1}{24\pi}\int_{S^1}\frac{l_n(\theta)}{\pi-l_n(\theta)}\dd\theta,
\]
where $l_n(\theta)$ is the length of the gap of $S^1\setminus\Sigma_n$ containing $\theta$ (set to $0$ for $\theta\in\Sigma_n$), since each gap $(u,v)$ of length $\beta$ contributes $\int_u^v \beta/(\pi-\beta)\dd\theta=g(\beta)$. Because $\Sigma_1\subseteq\Sigma_n$, $l_n(\theta)$ is uniformly bounded away from $\pi$ by the largest gap of $\Sigma_1$. For every $\theta\notin\Sigma$, $l_n(\theta)$ converges to the length of the gap of $S^1\setminus\Sigma$ containing $\theta$; for every $\theta\in\Sigma$ that is not an endpoint of a gap of $S^1\setminus\Sigma$, $\theta$ is accumulated from both sides by $\Sigma$ and hence $l_n(\theta)\to 0$. Since $S^1\setminus\Sigma$ has at most countably many gaps, $l_n(\theta)$ converges almost everywhere on $S^1$. Moreover, $W_{\Sigma_n}(H)$ decreases nestedly to $W_\Sigma(H)$ with area bounded by $CR^2$. Dominated convergence on both sides yields \eqref{eq:defect-mean}.
\end{proof}

\subsection{Finite versus infinite supporting normal sets}\label{subsec:polygon-char}
To separate polygons from all nonpolygons via $E_P(t)$, we use the uniform-topology large deviation principle for the scaled Brownian bridge.

\begin{lemma}[Large deviation bounds for scaled bridges]\label{lem:ldp}
In the space $C_0([0,1];\R^2)$ of continuous loops based at $0$ equipped with the uniform norm, the scaled bridge $\gamma_t=\sqrt{2t}\,B$ satisfies the large deviation principle at speed $1/t$ with good rate function
\begin{equation}\label{eq:action}
 I(\gamma)=\frac14\int_0^1|\dot\gamma(u)|^2\dd u
\end{equation}
for absolutely continuous loops $\gamma$, and $I(\gamma)=+\infty$ otherwise. Namely, for every open set $U$ and closed set $F$,
\[
 \liminf_{t\downarrow0} t\log\PP(\gamma_t\in U)\ge -\inf_U I, \qquad
 \limsup_{t\downarrow0} t\log\PP(\gamma_t\in F)\le -\inf_F I.
\]
Moreover, for any closed set $F$ and any exponent $m\ge0$, the weighted upper bound
\begin{equation}\label{eq:weighted-ldp}
 \limsup_{t\downarrow0} t\log\EE\bigl[(1+\|\gamma_t\|_\infty^m)\mathbf{1}_{\{\gamma_t\in F\}}\bigr]\le -\inf_F I
\end{equation}
holds.
\end{lemma}

\begin{proof}
By Schilder's theorem \cite[Theorem~5.2.3]{DemboZeitouni1998}, scaled standard Brownian motion $\sqrt{2t}\,W$ obeys the large deviation principle at speed $1/t$ with rate $\frac14\int_0^1|\dot w|^2\dd u$. Because the projection $w\mapsto w(u)-uw(1)$ is continuous in the uniform norm and carries $\sqrt{2t}\,W$ to $\gamma_t$, the contraction principle gives the rate function $\inf_{a\in\R^2}\frac14\int_0^1|\dot\gamma+a|^2\dd u$ for a loop $\gamma$. Since $\int_0^1\dot\gamma\dd u=0$, the linear drift $a$ is orthogonal to $\dot\gamma$ in $L^2([0,1])$, so the minimum occurs at $a=0$ and yields \eqref{eq:action}. For \eqref{eq:weighted-ldp}, truncate on $\|\gamma_t\|_\infty\le M$: on that event the factor $1+\|\gamma_t\|_\infty^m$ is at most $1+M^m$, while on $\|\gamma_t\|_\infty>M$ the Gaussian tail $\PP(sR>M)\le 4e^{-M^2/s^2}=4e^{-M^2/(2t)}$ gives a contribution of order $e^{-M^2/(3t)}$; letting $M\to\infty$ proves \eqref{eq:weighted-ldp}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:polygon}]
The asymptotic expansion \eqref{eq:heat-general} and the representation $E_P(t)=\EE\Delta_s$ were established in Proposition~\ref{prop:three-terms}.

If $P$ is a polygon, then $\Sigma=\supp S_p$ is finite, and each atom of $S_p$ has mass at least the shortest side length $a>0$. Because $W_\Sigma(H)\subseteq R\sec(\gamma/2)\D$, the perimeter measure $S_{\widetilde h}$ is also supported on $\Sigma$ with total mass at most $2\pi R\sec(\gamma/2)$. Hence for $sR$ below a positive threshold depending only on $P$, $S_p-sS_{\widetilde h}\ge 0$, so $p-s\widetilde h$ is a support function and $\Delta_s=0$ by Lemma~\ref{lem:defect}. Since $|\Delta_s|\le C(1+s^2 R^2)$ everywhere, the Gaussian tail of $R$ yields $E_P(t)=\EE\Delta_s=O(e^{-c/t})$ for some $c>0$.

Suppose conversely that $P$ is not a polygon, so $\Sigma$ is infinite. Translate $P$ so that $a\D\subseteq P\subseteq b\D$. Because $S_p$ is a finite measure of total mass $L(P)$, it has only finitely many atoms of mass at least $l$ for any $l>0$, and hence there exists $\alpha\in\Sigma$ with $S_p(\{\alpha\})<l$. Choose $0<l<c'_P=a/(3\sec(\gamma/2))$ and such an $\alpha$, and let $K$ be a straight segment of length $l$ starting at the origin and perpendicular to $n_\alpha$. Since $K\subseteq W_\Sigma(K)$ and $h_{W_\Sigma(K)}(\alpha)=h_K(\alpha)=0$, the supporting face of $W_\Sigma(K)$ in direction $n_\alpha$ contains $K$ and therefore has length at least $l$. Thus $S_{p-h_{W_\Sigma(K)}}(\{\alpha\})=S_p(\{\alpha\})-S_{h_{W_\Sigma(K)}}(\{\alpha\})<l-l=0$, so $p-h_{W_\Sigma(K)}$ is not a support function. Since $0\in W_\Sigma(K)\subseteq l\sec(\gamma/2)\D$ and $l\sec(\gamma/2)<a/2$, Lemma~\ref{lem:defect} gives $\Delta(P,W_\Sigma(K))>0$.

By Lemma~\ref{lem:normal-restriction}(b), $W_\Sigma$ is continuous in $d_H$, and mixed area continuity ensures continuity of $Q(p-h_{W_\Sigma(K')})$ in $d_H(K',K)$. Moreover, $(a/2)\D\subseteq P\ominus W_\Sigma(K)$ guarantees that small Hausdorff perturbations of $W_\Sigma(K')$ change $P\ominus W_\Sigma(K')$ only by small dilations about $0$, so $|P\ominus W_\Sigma(K')|$ is continuous near $K$. Since $\gamma\mapsto\conv\gamma([0,1])$ is continuous from $C_0([0,1];\R^2)$ to the Hausdorff metric, the loop $\gamma_0$ traversing $K$ from $0$ to its endpoint and back at constant speed $2l$ admits an open uniform neighborhood $U\subset\{\|\gamma\|_\infty<c'_P\}$ (with $c'_P$ as in the proof of Proposition~\ref{prop:three-terms}) on which $\Delta(P,W_\Sigma(\conv\gamma))>\eta>0$ for a fixed $\eta>0$.

The loop $\gamma_0$ has action $I(\gamma_0)=\frac14\int_0^1 (2l)^2\dd u=l^2$. By Lemma~\ref{lem:ldp}, $\liminf_{t\downarrow0} t\log\PP(\gamma_t\in U)\ge -l^2$. On $\{\|\gamma_t\|_\infty\le c'_P\}\setminus U$, we have $\Delta_s\ge 0$ by Lemma~\ref{lem:defect}, while on $\{\|\gamma_t\|_\infty>c'_P\}$ the bound $|\Delta_s|\le C(1+\|\gamma_t\|_\infty^2)$ and Lemma~\ref{lem:ldp} applied to the closed set $\{\|\gamma\|_\infty\ge c'_P\}$ give an absolute expectation $O(e^{-c_0/t})$ with $c_0>0$ independent of $l$. Choosing $l^2<c_0$ shows that $E_P(t)=\EE\Delta_s>0$ for all sufficiently small $t$ and $\liminf_{t\downarrow0} t\log E_P(t)\ge -l^2$. Letting $l\downarrow 0$ yields $\liminf_{t\downarrow0} t\log E_P(t)\ge 0$; since $E_P(t)=o(t)$, $\lim_{t\downarrow0} t\log E_P(t)=0$.
\end{proof}

\section{Single-side erosion and the shortest edge}\label{sec:singles}

Theorem~\ref{thm:polygon} reduces the comparison of any convex drum $Q\in\Kcal$ with a polygon $P$ to the polygonal setting. We now analyze the exponentially small remainder $E_P(t)$ on a polygon $P$, isolating the contribution of each individual edge below an explicit threshold where two adjacent sides cannot disappear together.

Let $P$ be a convex polygon with $N$ sides numbered counterclockwise, with indices taken modulo $N$. Write $[v_i,v_{i+1}]$ for the $i$th side, $\ell_i$ for its length, $\tau_i$ for its unit tangent, $n_i$ for its outer unit normal, and $b_i$ for its support number. Let $\delta_i\in(0,\pi)$ be the exterior turn from $\tau_i$ to $\tau_{i+1}$. For any vector $z=(z_1,\ldots,z_N)\in\R^N$ of formal support numbers at the normals $n_1,\ldots,n_N$, define the symmetric cyclic tridiagonal length operator $\Lop$ and its negative $M=-\Lop$ by
\begin{equation}\label{eq:length}
 (\Lop z)_i = \frac{z_{i-1}-z_i\cos\delta_{i-1}}{\sin\delta_{i-1}} + \frac{z_{i+1}-z_i\cos\delta_i}{\sin\delta_i},
 \qquad M=-\Lop.
\end{equation}
Geometrically, $(\Lop z)_i$ is the signed distance along the line $x\cdot n_i=z_i$ between its intersections with the adjacent lines $x\cdot n_{i-1}=z_{i-1}$ and $x\cdot n_{i+1}=z_{i+1}$ (so $\ell_i=(\Lop b)_i$). Equivalently, the sine interpolant of $z$ across each normal gap $(n_i,n_{i+1})$ has derivative jump $(\Lop z)_i$ at $n_i$, whence its quadratic area is $Q(z)=\frac12 z^T\Lop z$. Notice also that any translation vector $(v\cdot n_i)_{i=1}^N$ ($v\in\R^2$) lies in $\ker\Lop$.

\subsection{Isolated redundant constraints}\label{subsec:isolated-loss}
The simplest structural change during erosion $D=P\ominus K$ occurs when a single supporting line becomes redundant while both neighboring lines remain active. Extending those two neighbors past their intersection produces a formal triangle whose area $\frac12(-f_i)_+^2/M_{ii}$ accounts exactly for the erosion defect, as shown in Figure~\ref{fig:collapse}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[mechanism,x=1cm,y=1cm]
\begin{scope}
 \fill[inkteal!9] (-2.45,-1.56)--(0,-1.56)--(0,-1.05)--(-1.05,0)--(-2.45,0)--cycle;
 \draw[domainline] (-2.45,0)--(-1.05,0) (0,-1.05)--(0,-1.56);
 \draw[inkslate,densely dashed] (-1.05,0)--(0,0)--(0,-1.05);
 \draw[accentline,line width=1.9pt] (-1.05,0)--(0,-1.05);
 \fill[inkrust] (-1.05,0) circle(1.8pt) (0,-1.05) circle(1.8pt);
 \node[above,inkteal] at (-1.05,.17) {$a$};
 \node[right,inkteal] at (.15,-1.05) {$b$};
 \node[inkrust] at (-.94,-.85) {$f>0$};
 \node[font=\small] at (-1.04,-1.99) {Two corners};
\end{scope}
\begin{scope}[shift={(4.83,0)}]
 \fill[inkteal!9] (-2.45,-1.56) rectangle (0,0);
 \draw[domainline] (-2.45,0)--(0,0)--(0,-1.56);
 \draw[inkrust,dashed] (-.95,.95)--(.95,-.95);
 \fill[inkrust] (0,0) circle(2.1pt);
 \node[above,inkteal] at (-1.06,.18) {$a+b$};
 \node[inkrust] at (-.94,-.85) {$f=0$};
 \node[font=\small] at (-1.04,-1.99) {One corner};
\end{scope}
\begin{scope}[shift={(9.66,0)}]
 \fill[inkteal!9] (-2.45,-1.56) rectangle (0,0);
 \fill[inkrust!24] (0,0)--(0,1.05)--(1.05,0)--cycle;
 \draw[domainline] (-2.45,0)--(0,0)--(0,-1.56);
 \draw[inkslate,densely dashed] (0,1.05)--(0,0)--(1.05,0);
 \draw[accentline,dashed] (-.20,1.25)--(1.25,-.20);
 \node[inkrust] at (-.94,-.85) {$f<0$};
 \node[font=\small] at (-1.04,-1.99) {Redundant line};
 \draw[inkrust,thin,<-] (.25,.37)--(-.45,.74) node[left,inkrust] {$f^2/4$};
\end{scope}
\end{tikzpicture}
\caption{Transition across a single redundant constraint ($a=b=\pi/4$, $M_{ii}=\cot a+\cot b=2$). Fixing the two outer lines $x\le 0$, $y\le 0$ and moving the oblique constraint $x+y\le u$ outward changes its signed length $f=-\sqrt{2}\,u$ from positive to negative. Past $f=0$, the formal area $Q(z)$ subtracts the shaded triangle of area $(-f)_+^2/(2M_{ii})=f^2/4$ even though the true region remains unchanged.}
\label{fig:collapse}
\end{figure}

\begin{lemma}[Single-side defect identity]\label{lem:single-defect}
Let $D=P\ominus K$ have nonempty interior, and put $z_i=b_i-h_K(n_i)$, $q_i=h_D(n_i)$, $w=z-q$, and $f=\Lop z$. Then $w\ge 0$, $\Lop q=f+Mw\ge 0$, and $w_i(\Lop q)_i=0$ for every $i$. If no two adjacent entries of $w$ are positive, then
\begin{equation}\label{eq:single}
 |D|-Q(z)=\sum_{i\in\Vcal}\frac{(-f_i)_+^2}{2M_{ii}}, \qquad \Vcal=\{i : \delta_{i-1}+\delta_i<\pi\},
\end{equation}
where $x_+=\max(x,0)$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:normal-restriction}(c), $D$ is defined by the constraints $x\cdot n_i\le z_i$ ($1\le i\le N$), so $w=z-q\ge 0$, $S_q$ is supported on $\{n_1,\ldots,n_N\}$, and $(\Lop q)_i=S_q(\{n_i\})\ge 0$ is the actual length of the $n_i$-face of $D$ (possibly zero). Whenever $(\Lop q)_i>0$, the relative interior of that face consists of regular boundary points with unique normal $n_i$, forcing $w_i=0$; thus $w_i(\Lop q)_i=0$ for all $i$. Expanding $Q(z)=Q(q+w)$ gives
\[
 |D|-Q(z)=Q(q)-Q(q+w)=-w^T\Lop q-\frac12 w^T\Lop w=\frac12 w^T M w.
\]

Now assume no two adjacent entries of $w$ are positive. If $w_i>0$, then $w_{i-1}=w_{i+1}=0$ and $(\Lop q)_i=0$, so the open arc from $n_{i-1}$ to $n_{i+1}$ carries no length measure of $D$. By Lemma~\ref{lem:normal-restriction} applied to $D$, its closure lies in the normal cone at a single vertex of $D$ and hence spans less than $\pi$; thus $\delta_{i-1}+\delta_i<\pi$, i.e., $i\in\Vcal$, and
\[
 M_{ii}=\cot\delta_{i-1}+\cot\delta_i=\frac{\sin(\delta_{i-1}+\delta_i)}{\sin\delta_{i-1}\sin\delta_i}>0.
\]
From $0=(\Lop q)_i=f_i+M_{ii}w_i$, we obtain $-f_i=M_{ii}w_i>0$. On the other hand, at any index $j$ with $w_j=0$, the nonpositivity of the off-diagonal entries $M_{j,j\pm 1}=-\csc\delta$ together with $w\ge 0$ yields $f_j=(\Lop q)_j-(Mw)_j\ge -(Mw)_j\ge 0$, so $(-f_j)_+=0$ (and indices $j\notin\Vcal$ necessarily have $w_j=0$). Since $w_j w_{j+1}=0$ for all $j$, $w^T M w=\sum_{i\in\Vcal} M_{ii}w_i^2=\sum_{i\in\Vcal}(-f_i)_+^2/M_{ii}$, proving \eqref{eq:single}.
\end{proof}

\subsection{An action threshold for adjacent constraint losses}\label{subsec:adjacent-threshold}
To apply Lemma~\ref{lem:single-defect} to all sufficiently small Brownian loops, we need uniform lower bounds on both the inradius $\rin(P)$ and the diameter of every compact convex set $K$ producing adjacent positive entries in $w$.

\begin{lemma}[Geometric thresholds under bounded turns]\label{lem:thresholds}
Suppose every turn of $P$ satisfies $\delta_i\le\theta<\pi/2$, and let $a=\min_i\ell_i$. Then
\begin{equation}\label{eq:inradius-diam}
 2\rin(P)\ge a\cot(\theta/2),
\end{equation}
and for any compact convex $K$ such that $D=P\ominus K$ has nonempty interior, the existence of two adjacent positive entries of $w=z-q$ implies
\begin{equation}\label{eq:diam-bound}
 \diam K \ge a(1+\cos\theta).
\end{equation}
\end{lemma}

\begin{proof}
Inward translation of every supporting line of $P$ by $h>0$ replaces $b$ by $b-h\mathbf{1}$ and changes each formal length to
\[
 \bigl(\Lop(b-h\mathbf{1})\bigr)_i = \ell_i - h\bigl(\tan(\delta_{i-1}/2)+\tan(\delta_i/2)\bigr) \ge a - 2h\tan(\theta/2).
\]
Whenever $2h<a\cot(\theta/2)$, all formal lengths remain positive, so the sine interpolant of $b-h\mathbf{1}$ has positive derivative jumps at each $n_i$ and therefore defines a nonempty convex polygon contained in $P\ominus h\D$. Letting $h\uparrow \frac{a}{2}\cot(\theta/2)$ proves \eqref{eq:inradius-diam}.

Suppose now that $D=P\ominus K$ has nonempty interior and that $w$ has adjacent positive entries. Take a maximal consecutive string $w_i,\ldots,w_j>0$ of length at least two (note that at least one entry of $w$ vanishes by regular-point complementarity on $D$, and a string cannot omit only one normal since $2\pi>\pi$). By maximality, $w_{i-1}=w_{j+1}=0$, and by complementarity $(\Lop q)_k=0$ for $i\le k\le j$. Thus the open normal arc from $n_{i-1}$ to $n_{j+1}$ carries no length measure of $D$, so its closure lies in the normal cone at a single vertex $x$ of $D$ and has total angular span $\sum_{k=i-1}^j\delta_k<\pi$. Because $w_{i-1}=w_{j+1}=0$, both flanking constraints are active at $x$:
\[
 \max_{y\in x+K} y\cdot n_{i-1} = x\cdot n_{i-1}+h_K(n_{i-1})=b_{i-1}, \qquad
 \max_{y\in x+K} y\cdot n_{j+1} = x\cdot n_{j+1}+h_K(n_{j+1})=b_{j+1}.
\]
Since $x+K\subseteq P$, there exist contact points $z_-\in(x+K)\cap[v_{i-1},v_i]$ and $z_+\in(x+K)\cap[v_{j+1},v_{j+2}]$ (Figure~\ref{fig:adjacent-loss}(a)). Writing $z_-=v_i-u\tau_{i-1}$ and $z_+=v_{j+1}+v\tau_{j+1}$ with $u,v\ge 0$ gives
\begin{equation}\label{eq:displacement}
 z_+-z_- = u\tau_{i-1}+\sum_{k=i}^j \ell_k\tau_k + v\tau_{j+1}, \qquad u,v\ge 0.
\end{equation}

Let $\phi_k=\arg\tau_k$ be chosen continuously increasing across $k=i-1,\ldots,j+1$ so that $\phi_{k+1}-\phi_k=\delta_k$ and $\phi_{j+1}-\phi_{i-1}<\pi$. Let $\phi_*=\frac12(\phi_{i-1}+\phi_{j+1})$ be the bisector of the flanking tangent directions, and choose $\psi$ to be $\phi_*$ if $\phi_*\in[\phi_i,\phi_j]$, or the nearest endpoint of $[\phi_i,\phi_j]$ otherwise; put $e=(\cos\psi,\sin\psi)$ (Figure~\ref{fig:adjacent-loss}(b)). Then every tangent direction in \eqref{eq:displacement} makes angle strictly less than $\pi/2$ with $e$: if $\psi=\phi_*$, the extreme deviations are $\frac12(\phi_{j+1}-\phi_{i-1})<\pi/2$; if instead $\psi=\phi_i$ (meaning $\phi_*<\phi_i$), then $\psi-\phi_{i-1}=\delta_{i-1}\le\theta<\pi/2$ and $\phi_{j+1}-\psi<\phi_{j+1}-\phi_*<\pi/2$, and symmetrically if $\psi=\phi_j$. Hence all terms in \eqref{eq:displacement} have nonnegative inner product with $e$. Furthermore, since $j\ge i+1$, $\psi\in[\phi_i,\phi_j]$ is bracketed by two consecutive internal tangents $\tau_m,\tau_{m+1}$ ($i\le m<j$) with deviations $u_1=\psi-\phi_m\ge 0$ and $u_2=\phi_{m+1}-\psi\ge 0$ satisfying $u_1+u_2=\delta_m\le\theta$. Dropping the remaining nonnegative terms in $(z_+-z_-)\cdot e$ yields
\[
 \diam K \ge |z_+-z_-| \ge (z_+-z_-)\cdot e \ge \ell_m\cos u_1+\ell_{m+1}\cos u_2 \ge a(\cos u_1+\cos u_2) \ge a(1+\cos\theta),
\]
where the last inequality holds because $\cos u_1+\cos u_2=2\cos\bigl(\frac{u_1+u_2}{2}\bigr)\cos\bigl(\frac{u_1-u_2}{2}\bigr)\ge 2\cos^2\bigl(\frac{u_1+u_2}{2}\bigr)=1+\cos(u_1+u_2)\ge 1+\cos\theta$.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{minipage}[t]{.51\linewidth}
\centering\small\bfseries\color{inknavy} (a) Active flanking contacts\par\vspace{4pt}\normalfont
\begin{tikzpicture}[mechanism,x=.92cm,y=.92cm]
\path[use as bounding box] (-3.25,-0.35) rectangle (3.25,2.65);
\coordinate (vp) at (-2.593,0.335);
\coordinate (vi) at (-1.608,1.596);
\coordinate (vip1) at (-0.202,2.108);
\coordinate (vip2) at (1.479,1.751);
\coordinate (vn) at (2.590,0.600);
\coordinate (xD) at (0.0425,1.1887);
\coordinate (dl) at (-0.758,0.164);
\coordinate (dr) at (0.946,0.254);
\coordinate (zm) at (-1.889,1.237);
\coordinate (zp) at (1.964,1.249);
% Polygon P interior
\fill[inknavy!5] (vp)--(vi)--(vip1)--(vip2)--(vn)--cycle;
\draw[domainline] (vp)--(vi)--(vip1)--(vip2)--(vn);
% Eroded body D near x_D
\fill[inkteal!13] (dl)--(xD)--(dr)--cycle;
\draw[secondaryline] (dl)--(xD)--(dr);
% Shifted body x + K
\fill[inkrust!15] (xD) ellipse [x radius=1.95,y radius=0.35];
\draw[accentline] (xD) ellipse [x radius=1.95,y radius=0.35];
% Displacement chord z_- to z_+
\draw[inknavy,dashed,->,line width=.9pt] (zm)--(zp);
\fill[inkteal] (xD) circle (2pt);
\fill[inkrust] (zm) circle (2pt) (zp) circle (2pt);
\node[above left,inknavy] at (-2.35,0.65) {$i-1$};
\node[above,inknavy] at (-0.92,1.90) {$\ell_i$};
\node[above,inknavy] at (0.68,1.98) {$\ell_{i+1}$};
\node[above right,inknavy] at (2.35,0.85) {$j+1$};
\node[below,inkteal] at (0.04,0.62) {$D$};
\node[below right,inkteal] at (0.06,1.15) {$x$};
\node[above left=2pt,inkrust] at (zm) {$z_-$};
\node[above right=2pt,inkrust] at (zp) {$z_+$};
\node[inknavy,fill=white,inner sep=1pt] at (0.04,1.53) {$x+K$};
\node[inknavy] at (-2.42,1.95) {$P$};
\end{tikzpicture}
\end{minipage}
\hfill
\begin{minipage}[t]{.46\linewidth}
\centering\small\bfseries\color{inknavy} (b) Tangent fan and projection\par\vspace{4pt}\normalfont
\begin{tikzpicture}[mechanism,x=1.05cm,y=1.05cm]
\path[use as bounding box] (-0.25,-2.22) rectangle (3.55,2.25);
\coordinate (O) at (0,0);
\draw[softgrid,thin] (-62:1.9) arc[start angle=-62,end angle=68,radius=1.9];
% Angles: tau_{i-1}=52, tau_i=20, tau_{i+1}=-12, tau_{j+1}=-46, bisector=3 deg
\draw[inkslate,->,line width=.8pt] (O)--(52:2.05) node[above right] {$\tau_{i-1}$};
\draw[inknavy,->,line width=1.0pt] (O)--(20:2.05) node[right] {$\tau_i$};
\draw[inknavy,->,line width=1.0pt] (O)--(-12:2.05) node[right] {$\tau_{i+1}$};
\draw[inkslate,->,line width=.8pt] (O)--(-46:2.05) node[below right] {$\tau_{j+1}$};
\draw[accentline,->,line width=1.25pt] (O)--(3:2.28) node[right] {$e$};
\draw[inkteal] (20:1.22) arc[start angle=20,end angle=3,radius=1.22];
\draw[inkteal] (3:1.40) arc[start angle=3,end angle=-12,radius=1.40];
\node[inkteal] at (12:1.02) {$u_1$};
\node[inkteal] at (-5:1.18) {$u_2$};
\draw[inkslate,densely dotted] (52:1.62) arc[start angle=52,end angle=-46,radius=1.62];
\node[inkslate,fill=white,inner sep=1.2pt] at (-29:1.62) {$\scriptstyle <\pi$};
\node[inknavy] at (1.55,-2.02) {$u_1+u_2=\delta_i\le\theta$};
\end{tikzpicture}
\end{minipage}
\caption{Proof of Lemma~\ref{lem:thresholds}. Both panels are drawn in reflected orientation. (a) When two consecutive sides disappear ($w_i,w_{i+1}>0$, $j=i+1$) at a single vertex $x$ of $D=P\ominus K$, the translated body $x+K\subset P$ touches both flanking sides $i-1$ and $j+1$ at $z_-,z_+$ while avoiding the missing sides. (b) Projecting $z_+-z_-$ onto $e$ (the bisector $\phi_*$ of $\tau_{i-1},\tau_{j+1}$, shifted to the nearest endpoint of $[\arg\tau_i,\arg\tau_j]$ if outside) keeps all contributions in \eqref{eq:displacement} nonnegative, and two internal tangents $\tau_m,\tau_{m+1}$ bracketing $e$ give $\diam K\ge a(1+\cos\theta)$.}
\label{fig:adjacent-loss}
\end{figure}

\subsection{The single-side expectation and regime separation}\label{subsec:regime}
For any side $i\in\Vcal$ with obtuse interior endpoint angles $\alpha_i=\pi-\delta_{i-1}\in(\pi/2,\pi)$ and $\beta_i=\pi-\delta_i\in(\pi/2,\pi)$, define for $\ell>0$ and $\alpha,\beta\in(\pi/2,\pi)$ the single-side parameters and expectation
\begin{equation}\label{eq:signal}
\begin{gathered}
 p=\cot(\pi-\alpha),\qquad q=\cot(\pi-\beta),\qquad Y=B_2-\min_{0\le u\le 1} B_2(u),\\
 X=\max_{0\le u\le 1}\bigl(-B_1(u)-pY(u)\bigr)+\max_{0\le u\le 1}\bigl(B_1(u)-qY(u)\bigr),\qquad
 D_{\ell,\alpha,\beta}(t)=\frac{\EE\bigl[(\sqrt{2t}\,X-\ell)_+^2\bigr]}{2(p+q)}.
\end{gathered}
\end{equation}
Notice that $p,q>0$ and $X\ge 0$ pointwise (evaluating both maxima at a minimizer of $B_2$, where $Y=0$).

\begin{proposition}[Single-side asymptotic decomposition]\label{prop:single-expansion}
Let $P$ be a convex polygon whose endpoint angles $\alpha_i,\beta_i$ are obtuse for every $i\in\Vcal$. Suppose $0<d\le 2\rin(P)$ is such that, whenever $P\ominus K$ has nonempty interior and $w$ has adjacent positive entries, $\diam K\ge d$. Then for every $0<r<d$,
\begin{equation}\label{eq:range}
 E_P(t)=\sum_{i\in\Vcal} D_{\ell_i,\alpha_i,\beta_i}(t) + O(e^{-r^2/t}) \qquad (t\downarrow 0).
\end{equation}
In particular, if all turns of $P$ are at most $\theta<\pi/2$, then $\Vcal=\{1,\ldots,N\}$ and \eqref{eq:range} holds with
\begin{equation}\label{eq:range-c}
 d=a\,c(\theta), \qquad c(\theta)=\min\{\cot(\theta/2),\,1+\cos\theta\}>1.
\end{equation}
\end{proposition}

\begin{proof}
For each $i\in\Vcal$, rotate $P$ so that $\tau_i=(1,0)$ and $n_i=(0,-1)$; by isotropy, the law of $B=(B_1,B_2)$ is unchanged. Shifting $B$ vertically by $-\min B_2$ adds a translation vector annihilated by $\Lop$, leaving $f_i=\ell_i-s(\Lop h_H)_i$ unchanged. With $n_{i-1}=(-\sin\delta_{i-1},-\cos\delta_{i-1})$ and $n_{i+1}=(\sin\delta_i,-\cos\delta_i)$, \eqref{eq:length} gives
\[
 (\Lop h_{(B_1,Y)})_i = \frac{\max(-B_1\sin\delta_{i-1}-Y\cos\delta_{i-1})}{\sin\delta_{i-1}}
 +\frac{\max(B_1\sin\delta_i-Y\cos\delta_i)}{\sin\delta_i} \stackrel{d}{=} X,
\]
and $M_{ii}=\cot\delta_{i-1}+\cot\delta_i=p+q$, so $\EE\bigl[(-f_i)_+^2/(2M_{ii})\bigr]=D_{\ell_i,\alpha_i,\beta_i}(t)$.

Take $K=sH$ with $H=\conv B([0,1])$. On the event $\Omega_{\mathrm{good}}$ where $P\ominus sH$ has nonempty interior and $w$ has no adjacent positive entries, Lemma~\ref{lem:single-defect} gives $|P\ominus sH|-Q(p_P-s\widetilde h)=\sum_{i\in\Vcal}(-f_i)_+^2/(2M_{ii})$. By Proposition~\ref{prop:three-terms}, $E_P(t)=\EE[|P\ominus sH|-Q(p_P-s\widetilde h)]$, so
\[
 E_P(t)-\sum_{i\in\Vcal}D_{\ell_i,\alpha_i,\beta_i}(t)
 =\EE\!\left[\left(|P\ominus sH|-Q(p_P-s\widetilde h)-\sum_{i\in\Vcal}\frac{(-f_i)_+^2}{2M_{ii}}\right)\mathbf{1}_{\Omega_{\mathrm{good}}^c}\right].
\]

By hypothesis, $\Omega_{\mathrm{good}}^c$ is contained in $F=F_{\mathrm{fit}}\cup\{\gamma\in C_0([0,1];\R^2):\diam(\conv\gamma([0,1]))\ge d\}$, where $F_{\mathrm{fit}}=\{\gamma:\operatorname{int}(P\ominus\conv\gamma([0,1]))=\varnothing\}$. Both sets in the union are closed in the uniform norm because strict fit inside $P^\circ$ is open and $\gamma\mapsto\conv\gamma$ is continuous. Any rectifiable closed curve of length $l$ lies in a disk of radius $l/4$: choose two points dividing its arclength into two halves of length $l/2$; by the triangle inequality, any point on the curve has sum of distances to these two points at most $l/2$, hence distance at most $l/4$ to their midpoint. For a loop of finite action \eqref{eq:action}, Cauchy--Schwarz yields $l\le 2\sqrt{I(\gamma)}$, so $\gamma\in F_{\mathrm{fit}}$ forces $l/4\ge\rin(P)$ and $I(\gamma)\ge 4\rin(P)^2$, while $\diam(\conv\gamma)\ge d$ forces $l/2\ge d$ and $I(\gamma)\ge d^2$. Thus $\inf_F I\ge\min\{4\rin(P)^2,d^2\}=d^2$. Since the difference between $|P\ominus sH|-Q(p_P-s\widetilde h)$ and $\sum_{i\in\Vcal}(-f_i)_+^2/(2M_{ii})$ grows at most quadratically in $\|\gamma_t\|_\infty$, the weighted large deviation bound \eqref{eq:weighted-ldp} yields \eqref{eq:range}. When all turns are at most $\theta<\pi/2$, every $\delta_{i-1}+\delta_i<\pi$, so $\Vcal=\{1,\ldots,N\}$, and Lemma~\ref{lem:thresholds} gives \eqref{eq:range-c} (with $c(\theta)>1$ since $\cot(\theta/2)>1$ and $1+\cos\theta>1$ on $(0,\pi/2)$).
\end{proof}

\subsection{The shortest side from the heat trace}\label{subsec:shortest}
We can now read the shortest side length directly from the logarithmic decay rate of $E_P(t)$.

\begin{lemma}[Exponential decay rate of $D_{\ell,\alpha,\beta}$]\label{lem:single-rate}
For every $\ell>0$ and $\alpha,\beta\in(\pi/2,\pi)$, we have $D_{\ell,\alpha,\beta}(t)>0$ for all $t>0$ and
\[
 \lim_{t\downarrow 0} t\log D_{\ell,\alpha,\beta}(t) = -\ell^2.
\]
\end{lemma}

\begin{proof}
Since $p,q>0$ and $Y\ge 0$, $X\le \max(-B_1)+\max(B_1)\le\diam H$. Thus $\sqrt{2t}\,X\ge\ell$ implies $\diam(sH)\ge\ell$, which requires action at least $\ell^2$ as in Proposition~\ref{prop:single-expansion}. Applying \eqref{eq:weighted-ldp} to $\{\gamma:\diam(\conv\gamma)\ge\ell\}$ with the quadratic bound $(X(\gamma_t)-\ell)_+^2\le\diam(\conv\gamma_t)^2\le 4\|\gamma_t\|_\infty^2$ gives $\limsup_{t\downarrow0} t\log D_{\ell,\alpha,\beta}(t)\le -\ell^2$.

For the lower bound, fix $\varepsilon>0$ and consider the loop $\gamma_0$ traversing $[0,\ell+\varepsilon]\times\{0\}$ out and back at constant speed $2(\ell+\varepsilon)$, for which $I(\gamma_0)=(\ell+\varepsilon)^2$ and $X(\gamma_0)=\ell+\varepsilon$. On a sufficiently small open uniform neighborhood $U$ of $\gamma_0$, the scaled functional $\sqrt{2t}\,X$ exceeds $\ell+\varepsilon/2$, so $D_{\ell,\alpha,\beta}(t)\ge\frac{\varepsilon^2}{8(p+q)}\PP(\gamma_t\in U)$. By Lemma~\ref{lem:ldp}, $\liminf_{t\downarrow0} t\log D_{\ell,\alpha,\beta}(t)\ge -(\ell+\varepsilon)^2$; letting $\varepsilon\downarrow 0$ proves the limit. Since $X\ge 0$, $(\sqrt{2t}\,X-\ell)_+^2$ is nondecreasing in $t$, so positivity for small $t$ implies positivity for all $t>0$.
\end{proof}

\begin{corollary}[Common shortest side and common cutoff]\label{cor:common-cutoff}
Let $P$ be a polygon satisfying the hypotheses of Theorem~\ref{thm:endpoint}, and let $Q\in\Kcal$ be isospectral to $P$. Then $Q$ is a polygon whose turns are all at most $\theta$, whose shortest side equals $a(P)=a$ via
\begin{equation}\label{eq:short}
 a^2 = -\lim_{t\downarrow0} t\log E_P(t),
\end{equation}
and for which Proposition~\ref{prop:single-expansion} holds with the same cutoff $d=a\,c(\theta)$ as for $P$.
\end{corollary}

\begin{proof}
By Theorem~\ref{thm:polygon}, $Q$ is a polygon and $E_Q(t)=E_P(t)$ for all $t>0$, with $c_Q=c_P$. Since $g(u)=u^2/(\pi-u)$ is nonnegative and strictly increasing on $[0,\pi)$, \eqref{eq:criterion} gives $g(\delta_j(Q))\le \sum_k g(\delta_k(Q))=24\pi(c_P-1/6)\le g(\theta)$, so every turn of $Q$ is at most $\theta<\pi/2$. Applying Proposition~\ref{prop:single-expansion} to $P$ (choosing $a<r<d$) and Lemma~\ref{lem:single-rate} to each side gives \eqref{eq:short}; the same relation for $Q$ forces $a(Q)=a(P)=a$, and hence \eqref{eq:range} holds for both $P$ and $Q$ with $d=a\,c(\theta)$.
\end{proof}

\section{Ray-to-ray excursion kernels and the Laplace transform}\label{sec:scattering}

Although \eqref{eq:short} recovers the shortest side length $a$, its exponential decay rate alone cannot separate multiple sides of equal length, nor can it identify their endpoint angles $\alpha_i,\beta_i$. To disentangle these parameters, we replace the two coupled maxima inside $D_{\ell,\alpha,\beta}(t)$ by a loop-measure decomposition between two angled rays.

Fix $\ell>0$ and $\alpha,\beta\in(\pi/2,\pi)$, with $p=\cot(\pi-\alpha)>0$ and $q=\cot(\pi-\beta)>0$. For $k>0$, introduce the transform
\begin{equation}\label{eq:mass}
 \Fcal_{\ell,\alpha,\beta}(k)=\int_0^\infty e^{-k^2t}\,\frac{D_{\ell,\alpha,\beta}(t)}{4\pi t^2}\dd t.
\end{equation}
The exponential estimate $D_{\ell,\alpha,\beta}(t)=O(e^{-r^2/t})$ ($0<r<\ell$) from Lemma~\ref{lem:single-rate} ensures convergence at $t=0$, while $D_{\ell,\alpha,\beta}(t)\le C t\EE[R^2]=O(t)$ gives convergence at $t=\infty$ for every $k>0$.

\subsection{Loop-measure decomposition into first hits}\label{subsec:loop-trace}
In the upper half-plane $\Hy=\{y>0\}$, consider the two rays issuing from $0$ and $\ell$ on the real axis at interior angles $\alpha$ and $\beta$:
\[
 L_-=\{x=-p y : y>0\}, \qquad L_+=\{x=\ell+q y : y>0\}.
\]
Because $\ell+qy>-py$ for all $y>0$, $L_-$ lies strictly to the left of $L_+$ at every height. For distinct rays $A,B\in\{L_-,L_+,S_0,S_\ell\}$ in $\Hy$, write $H_{AB}$ for the first-hit kernel from a point of $A$ to $B$ for Brownian motion with generator $\Delta$, killed upon hitting $\R=\partial\Hy$ and weighted by $e^{-k^2 T_B}$ at the first hitting time $T_B$ of $B$. Write subscripts $-,+$ for $L_-,L_+$, and let $\Tr$ on products of crossing kernels denote cyclic integration against arclength along the corresponding rays (e.g., $\Tr(H_{AB}H_{BA})=\int_{A\times B}H_{AB}(x,y)H_{BA}(y,x)\dd s(x)\dd s(y)$).

\begin{proposition}[Loop trace expansion]\label{prop:loop-trace}
For all $\ell>0$, $\alpha,\beta\in(\pi/2,\pi)$, and $k>0$,
\begin{equation}\label{eq:count}
 \Fcal_{\ell,\alpha,\beta}(k)=\sum_{j\ge 1}\frac1j\Tr\bigl((H_{-+}H_{+-})^j\bigr).
\end{equation}
\end{proposition}

\begin{proof}
Translate the scaled bridge $sB$ horizontally by $a\in\R$ and vertically so that its minimum height is $h>0$; that is, shift the bridge to $(a,h)+s(B_1,Y)$. Because $L_-$ and $L_+$ are ordered at every height, this continuous loop stays in $\Hy$ and hits both $L_-$ and $L_+$ precisely when $h>0$ and
\[
 \ell+qh-s\max(B_1-qY) \le a \le s\max(-B_1-pY)-ph
\]
(endpoints of the interval contribute zero integral). Note that the root of the shifted loop is $(x_0,y_0)=(a,h-s\min B_2)$, so $\dd a\dd h=\dd x_0\dd y_0$ over $\{y_0>-s\min B_2\}=\{(x_0,y_0)+sB([0,1])\subset\Hy\}$. Integrating the interval length $(sX-\ell-(p+q)h)_+$ over $h>0$ and taking expectations gives
\[
 D_{\ell,\alpha,\beta}(t)=\int_{\Hy}\PP\bigl(z+sB([0,1])\subset\Hy,\ (z+sB)\cap L_-\ne\varnothing,\ (z+sB)\cap L_+\ne\varnothing\bigr)\dd z.
\]
Hence \eqref{eq:mass} integrates the killed Brownian-bridge mass $(4\pi t)^{-1}\PP(\cdots)$ of rooted loops staying in $\Hy$ and hitting both $L_-$ and $L_+$, weighted by $e^{-k^2 t}/t$.

To express this loop integral via first-hit kernels in the spirit of the loop trace identity of \cite{Dubedat2009}, temporarily omit the factor $e^{-k^2 t}$ and track the elapsed time of each crossing. Let $p_U(t,x,z)$ be the heat kernel for generator $\Delta$ killed on leaving an open set $U\subset\Hy$. For distinct rays $A,B\subset\Hy$, let $b_B(t,x,y)$ denote the joint density (in time $t$ and arclength $y\in B$) of the first hit of $B$ before hitting $\R$, starting at $x\in\Hy\setminus B$. On any interior segment of $B$ away from time zero and the vertex on $\R$, $p_{\Hy\setminus B}$ is smooth up to each approached side of $B$ by odd reflection. For a smooth test function $\phi(u,z)$ compactly supported in a space-time neighborhood of such an interior piece (away from $u=0$ and the vertex), applying It\^o's formula to $\phi(u,X_u)$ up to exit $\tau$ from $\Hy\setminus B$ (for Brownian motion $X_u$ of generator $\Delta$, so $\dd\phi=(\partial_u+\Delta)\phi\dd u+\text{martingale}$) yields
\[
 \EE_x[\phi(\tau,X_\tau)] = \int_0^\infty\int_{\Hy\setminus B} p_{\Hy\setminus B}(u,x,z)(\partial_u+\Delta_z)\phi(u,z)\dd z\dd u.
\]
Integrating by parts and using $(\partial_u-\Delta_z)p_{\Hy\setminus B}=0$ leaves precisely the inward normal derivative of $p_{\Hy\setminus B}$ on the approached side of $B$ paired with $\phi$; exhausting the open ray suffices because the endpoint on $\R$ is polar. Thus $b_B(t,x,y)$ exists and is nonnegative. For $x\in A$, conditioning at an intermediate time $u\in(0,t)$ by the Markov property and integrating $u\in(0,t)$ gives
\begin{equation}\label{eq:mark}
 t\,b_B(t,x,y) = \int_0^t\int_{\Hy\setminus B} p_{\Hy\setminus B}(u,x,z)\,b_B(t-u,z,y)\dd z\dd u.
\end{equation}

Consider the time-$t$ density version of $\Tr\bigl((H_{AB}H_{BA})^j\bigr)$ (with $A=L_-$, $B=L_+$), multiplied by $t$ and decomposed as the sum of the $2j$ individual crossing times using \eqref{eq:mark}. Each summand marks a root $z\in\Hy\setminus(A\cup B)$ (since $A\cup B$ has zero planar measure) inside one of the $2j$ crossings:
\begin{itemize}
\item If the marked crossing is one of the $j$ $A$-to-$B$ crossings, reading the cycle forward from $z$ gives a path that first hits $B$, then $A$, repeating this $(B,A)$-pair $j$ times in all, and finally returns from $A$ to $z$ while avoiding $B$ (and $\R$).
\item If the marked crossing is one of the $j$ $B$-to-$A$ crossings, reading forward from $z$ gives $j$ alternating $(A,B)$-pairs followed by a return from $B$ to $z$ avoiding $A$ (and $\R$).
\end{itemize}
Fixing the endpoint at the root $z$ gives the exact stopped heat-kernel bridge mass for those prescribed hits and final avoidance: at any stopping time $\sigma\le t-\varepsilon$ (with $\sigma$ the last prescribed alternating hit), the bridge measure to $z$ times the free kernel has density $p_{\R^2}(t-\sigma,X_\sigma,z)$ on stopped Brownian paths, and requiring avoidance of $B\cup\R$ (respectively $A\cup\R$) on the final segment replaces $p_{\R^2}$ by $p_{\Hy\setminus B}$ (respectively $p_{\Hy\setminus A}$); letting $\varepsilon\downarrow 0$ recovers the product with \eqref{eq:mark}.

Conversely, almost every rooted loop in $\Hy$ hitting both $A$ and $B$ has its root $z\notin A\cup B$, and since the distance between $A$ and $B$ is positive, makes finitely many alternations between them. If its last visit to $A\cup B$ lies on $A$, start from its first visit to $B$ (ignoring earlier visits to $A$) and alternate first hits until $B$ is no longer visited; this uniquely matches the $A$-to-$B$ description for a unique $j\ge 1$, and cyclic permutation over the $j$ $A$-to-$B$ slots counts that rooted loop $j$ times. Loops whose last visit lies on $B$ match the $B$-to-$A$ description $j$ times. Dividing by $jt$, multiplying by $e^{-k^2 t}$, and integrating over $t>0$ yields \eqref{eq:count} by Tonelli's theorem on nonnegative kernels, without any trace-class hypothesis on the unbounded rays (equivalently, one may kill at a large semicircle and pass to the limit by monotone convergence).
\end{proof}

\subsection{Reduction of wedge exit kernels to strip convolutions}\label{subsec:strip-kernel}
Let $S_0=\{x=0,y>0\}$ and $S_\ell=\{x=\ell,y>0\}$ be the vertical half-lines erected over $0$ and $\ell$ (Figure~\ref{fig:roundtrip}(a)). Define the return operators
\[
 C_\alpha=H_{0-}H_{-0}, \qquad C_\beta=H_{\ell+}H_{+\ell},
\]
and let $T_\ell$ denote the first-hit kernel from either vertical line to the other in $\Hy$, identifying both verticals with height $y\in(0,\infty)$. Because $S_0$ separates $L_-$ from $S_\ell$ and $S_\ell$ separates $S_0$ from $L_+$, continuity gives $H_{-+}=H_{-0}T_\ell H_{\ell+}$ and $H_{+-}=H_{+\ell}T_\ell H_{0-}$. By the strong Markov property and cyclic permutation inside \eqref{eq:count},
\begin{equation}\label{eq:cyclic}
 \Fcal_{\ell,\alpha,\beta}(k)=\sum_{j\ge 1}\frac1j\Tr\bigl((C_\alpha T_\ell C_\beta T_\ell)^j\bigr).
\end{equation}

Across the strip $[0,\ell]\times(0,\infty)$, a sine mode $\sin(\xi y)$ decays by $\exp(-\ell\sqrt{k^2+\xi^2})$. Setting $\xi=k\sinh u$ ($u>0$) converts the angular wedge problems defining $C_\alpha$ and $C_\beta$ into horizontal strip convolutions in the rapidity variable $u$. Recall that on a horizontal strip $\R\times(0,\gamma)$ of width $\gamma>0$, the Poisson kernel at height $\eta\in(0,\gamma)$ for data on the upper edge $\eta=\gamma$ and zero on $\eta=0$ has density and Fourier multiplier (sending $e^{i\mu v}$ to $\widehat P_{\gamma,\eta}(\mu)e^{i\mu v}$)
\begin{equation}\label{eq:strip}
 P_{\gamma,\eta}(v)=\frac{\sin(\pi\eta/\gamma)}{2\gamma\{\cosh(\pi v/\gamma)+\cos(\pi\eta/\gamma)\}}, \qquad
 \widehat P_{\gamma,\eta}(\mu)=\frac{\sinh(\eta\mu)}{\sinh(\gamma\mu)},
\end{equation}
obtained via the conformal map $\zeta=e^{\pi(v+i\eta)/\gamma}$ to the upper half-plane (and uniqueness of bounded strip solutions, for example by stopping Brownian motion at exit).

For $\alpha\in(\pi/2,\pi)$, set $w=\pi/\alpha\in(1,2)$ and $z=\tan(\pi(w-1)/2)>0$, and define
\begin{equation}\label{eq:kernel}
 R_\alpha(v)=P_{\alpha,\pi-\alpha}(v)=\frac{wz}{2\pi}\,\frac{1}{1+(1+z^2)\sinh^2(wv/2)}, \qquad
 K_\alpha(u,v)=R_\alpha(u-v)-R_\alpha(u+v).
\end{equation}
Put $f_u(y)=\sin(ky\sinh u)$.

\begin{lemma}[Diagonalization of the return operator]\label{lem:return-kernel}
For every $\alpha\in(\pi/2,\pi)$ and $k>0$, the kernel $K_\alpha(u,v)$ is symmetric, bounded, real analytic, and strictly positive on $(0,\infty)^2$, and the return operator $C_\alpha$ acts on the sine modes by
\begin{equation}\label{eq:return}
 (C_\alpha f_u)(y)=\int_0^\infty K_\alpha(u,v)f_v(y)\dd v \qquad (u>0,\ y>0).
\end{equation}
\end{lemma}

\begin{proof}
Using $\sin(\pi(w-1))=2z/(1+z^2)$, $\cos(\pi(w-1))=(1-z^2)/(1+z^2)$, and $\cosh(wv)=1+2\sinh^2(wv/2)$ in \eqref{eq:strip} yields \eqref{eq:kernel}. Since $wz>0$ and $v\mapsto R_\alpha(v)$ is even and strictly decreasing on $[0,\infty)$, $u,v>0$ implies $|u-v|<u+v$ and hence $K_\alpha(u,v)>0$; boundedness, symmetry, and real analyticity are immediate from $1+(1+z^2)\sinh^2(wv/2)\ge 1$.

To verify \eqref{eq:return}, consider for $r>0$ and $0\le\eta\le\pi/2$ the function
\[
 B_\eta(r,v)=e^{-kr\cos\eta\cosh v}\sin(kr\sin\eta\sinh v)=\operatorname{Im}\bigl(-e^{-kr\cosh(v+i\eta)}\bigr).
\]
Being the imaginary part of a holomorphic function of $v+i\eta$, $B_\eta$ is harmonic in $(v,\eta)$, with boundary values $B_0(r,v)=0$ and $B_{\pi/2}(r,v)=\sin(kr\sinh v)=f_v(r)$. In spatial polar coordinates $(x',y')=(r\cos\eta,r\sin\eta)$, $B_\eta(r,v)=\operatorname{Im}(-e^{-kx'\cosh v-iky'\sinh v})$ satisfies $(\Delta-k^2)B_\eta=0$. Combining the polar Laplacian with $\partial_\eta^2 B_\eta=-\partial_v^2 B_\eta$ yields
\begin{equation}\label{eq:two-pdes}
 \bigl((r\partial_r)^2-(kr)^2\bigr)B_\eta = \partial_v^2 B_\eta.
\end{equation}

We apply the two factors of $C_\alpha=H_{0-}H_{-0}$ in turn (Figure~\ref{fig:roundtrip}(b)). First, from $L_-$ to $S_0$ we work in the upper-left quadrant, measuring polar angle $\eta$ from the negative real axis $(-\infty,0)$ so that $L_-$ lies at $\eta=\pi-\alpha\in(0,\pi/2)$ and $S_0$ at $\eta=\pi/2$. Because $B_\eta$ is bounded ($|B_\eta|\le 1$), solves $(\Delta-k^2)B_\eta=0$ with boundary data $0$ on $\eta=0$ and $f_v(r)$ on $\eta=\pi/2$, stopping planar Brownian motion in a truncated sector $\{\epsilon<r<R,\,0<\eta<\pi/2\}$ and letting $\epsilon\downarrow 0$ (the vertex is polar) and $R\to\infty$ (controlled by $e^{-k^2 T_{\partial B_R}}\to 0$) identifies $(H_{-0}f_v)(r)=B_{\pi-\alpha}(r,v)$. Moreover, as a bounded harmonic function in $(v,\eta)$ on the strip $0<\eta<\pi/2$, $B_{\pi-\alpha}(r,v)=\bigl(P_{\pi/2,\pi-\alpha}*_v f_\cdot(r)\bigr)(v)$.

Second, for $H_{0-}$ (starting on $S_0$ and stopping at $L_-\cup\R$), measure polar angle $\theta$ from the positive real axis $(0,\infty)$, so $L_-$ lies at $\theta=\alpha$ and $S_0$ at $\theta=\pi/2$. Define in the wedge $0<\theta<\alpha$
\[
 U(r,\theta,v)=\bigl(P_{\alpha,\theta}*_v B_{\pi-\alpha}(r,\cdot)\bigr)(v).
\]
By strip harmonicity of $P_{\alpha,\theta}$, $\partial_\theta^2 U=-\partial_v^2 U$. Since $\cos(\pi-\alpha)>0$ provides rapid decay in $v$ on compact $r$-intervals, differentiating under the integral and integrating by parts against \eqref{eq:two-pdes} gives $((r\partial_r)^2-(kr)^2)U=\partial_v^2 U=-\partial_\theta^2 U$, so $(\Delta-k^2)U=0$. As $\theta\downarrow 0$, $\int_\R P_{\alpha,\theta}=\theta/\alpha\to 0$ gives $U\to 0$, while as $\theta\uparrow\alpha$, $U\to B_{\pi-\alpha}(r,v)$. Boundedness of $U$ and the same truncated-wedge argument give $U(r,\pi/2,v)=(C_\alpha f_v)(r)$ (and note that $v\leftrightarrow u$ is symmetric). Evaluating at $\theta=\pi/2$ and substituting $B_{\pi-\alpha}(r,\cdot)=P_{\pi/2,\pi-\alpha}*_v f_\cdot(r)$, the two integrable strip Poisson kernels convolve to a kernel with Fourier multiplier
\[
 \frac{\sinh(\pi\mu/2)}{\sinh(\alpha\mu)}\,\frac{\sinh((\pi-\alpha)\mu)}{\sinh(\pi\mu/2)}
 =\frac{\sinh((\pi-\alpha)\mu)}{\sinh(\alpha\mu)}=\widehat P_{\alpha,\pi-\alpha}(\mu)=\widehat R_\alpha(\mu).
\]
Because $v\mapsto f_v(y)$ is odd and bounded, folding the integral onto $(0,\infty)$ gives \eqref{eq:return}.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{minipage}[t]{0.47\linewidth}
\centering\small\bfseries\color{inknavy} (a) A round trip between two rays\par\vspace{5pt}\normalfont
\begin{tikzpicture}[mechanism]
\path[use as bounding box] (-2.1,-.85) rectangle (4.65,4.05);
\draw[inkslate,line width=.8pt] (-2,0)--(4.5,0);
\draw[domainline] (0,0)--(-1.65,3.55) node[above left] {$L_-$};
\draw[domainline] (2.6,0)--(4.25,3.55) node[above right] {$L_+$};
\draw[inkteal,dashed,line width=.9pt] (0,0)--(0,3.68) node[above] {$S_0$};
\draw[inkteal,dashed,line width=.9pt] (2.6,0)--(2.6,3.68) node[above] {$S_\ell$};
\draw[inkrust,line width=2pt] (0,0)--(2.6,0);
\draw[accentline,-{Stealth[length=1.8mm]}] (-.99,2.13) .. controls (.45,3.12) and (2.92,2.85) .. (3.59,2.13);
\draw[accentline,-{Stealth[length=1.8mm]}] (3.59,2.13) .. controls (2.28,1.28) and (.18,1.12) .. (-.99,2.13);
\fill[inkrust] (-.99,2.13) circle (1.9pt) (3.59,2.13) circle (1.9pt);
\node[inkteal,anchor=east] at (-.16,3.1) {$C_\alpha$};
\node[inkteal,anchor=west] at (2.76,3.1) {$C_\beta$};
\node[inkamber,fill=white,inner sep=1pt] at (1.3,1.97) {$T_\ell$};
\draw[inkslate] (.48,0) arc[start angle=0,end angle=115,radius=.48];
\draw[inkslate] (2.12,0) arc[start angle=180,end angle=65,radius=.48];
\node[inknavy] at (.35,.66) {$\alpha$};\node[inknavy] at (2.25,.66) {$\beta$};
\node[below] at (0,0) {$0$};\node[below] at (2.6,0) {$\ell$};
\node[inkrust,below] at (1.3,-.27) {edge};
\end{tikzpicture}
\end{minipage}
\hfill
\begin{minipage}[t]{0.49\linewidth}
\centering\small\bfseries\color{inknavy} (b) Wedge angles for $C_\alpha=H_{0-}H_{-0}$\par\vspace{5pt}\normalfont
\begin{tikzpicture}[mechanism]
\path[use as bounding box] (-3.05,-.85) rectangle (2.9,4.05);
\fill[inkteal!8] (0,0) -- (2.5,0) arc[start angle=0,end angle=118,radius=2.5] -- cycle;
\fill[inkrust!10] (0,0) -- (-2.5,0) arc[start angle=180,end angle=90,radius=2.5] -- cycle;
\draw[inkslate,line width=.8pt] (-2.6,0)--(2.6,0);
\draw[domainline] (0,0)--(118:3.1) node[above left] {$L_-$};
\draw[inkteal,dashed,line width=.9pt] (0,0)--(0,3.25) node[above] {$S_0$};
\draw[inkrust,->] (-1.15,0) arc[start angle=180,end angle=118,radius=1.15];
\node[inkrust,anchor=east] at (146:1.25) {$\eta=\pi-\alpha$};
\draw[inkteal,->] (0.78,0) arc[start angle=0,end angle=90,radius=0.78];
\node[inkteal] at (42:1.36) {$\theta=\pi/2$};
\draw[inknavy,->] (2.02,0) arc[start angle=0,end angle=118,radius=2.02];
\node[inknavy] at (60:2.24) {$\alpha$};
\node[below] at (0,0) {$0$};
\node[inknavy,align=center] at (0,-.52) {$\widehat P_{\alpha,\pi/2}\,\widehat P_{\pi/2,\pi-\alpha}=\widehat R_\alpha$};
\end{tikzpicture}
\end{minipage}
\caption{Decomposition of the round-trip transform $\Fcal_{\ell,\alpha,\beta}(k)$. (a) Every crossing between $L_-$ and $L_+$ traverses $S_0$ and $S_\ell$, factoring the trace into vertical crossings $T_\ell$ and ray-return operators $C_\alpha,C_\beta$. (b) For $C_\alpha=H_{0-}H_{-0}$, $H_{-0}$ evaluates $B_{\pi-\alpha}$ in the upper-left quadrant ($0<\eta<\pi/2$) and $H_{0-}$ solves the wedge $0<\theta<\alpha$ at $\theta=\pi/2$, composing two strip Poisson multipliers into $\widehat R_\alpha$.}
\label{fig:roundtrip}
\end{figure}

\subsection{High-frequency asymptotics via sine inversion}\label{subsec:high-freq}
We now evaluate the trace \eqref{eq:cyclic} in the rapidity coordinates $u,v>0$ and isolate the leading first-round-trip integral.

\begin{proposition}[First round-trip expansion]\label{prop:first-trip}
For $\ell>0$ and $\alpha,\beta\in(\pi/2,\pi)$, as $k\to\infty$,
\begin{equation}\label{eq:first}
 \Fcal_{\ell,\alpha,\beta}(k)=I_{\alpha\beta}(k\ell)+O(e^{-4k\ell}), \qquad
 I_{\alpha\beta}(\lambda):=\int_0^\infty\!\!\int_0^\infty e^{-\lambda(\cosh u+\cosh v)}K_\alpha(u,v)K_\beta(u,v)\dd u\dd v.
\end{equation}
\end{proposition}

\begin{proof}
Set $\xi(u)=k\sinh u$ and $\omega(u)=k\cosh u$, so $\dd\xi=\omega(u)\dd u$. From $(0,y)\in S_0$, the distance to the line containing $L_-$ is $-y\cos\alpha>0$. Solving $(\Delta-k^2)u=0$ in one dimension orthogonal to that line gives the Laplace transform upper bound $e^{ky\cos\alpha}$ for hitting the line; since returning to $S_0$ occurs with probability at most one,
\begin{equation}\label{eq:integrability}
 C_\alpha\mathbf{1}(y)\le e^{ky\cos\alpha}, \qquad \int_0^\infty C_\alpha\mathbf{1}(y)\dd y < \infty,
\end{equation}
and the analogous bound holds for $C_\beta$. For each $u>0$, $|f_u|\le 1$ and nonnegativity of $C_\alpha$ imply $|(C_\alpha f_u)(y)|\le C_\alpha\mathbf{1}(y)$, so $y\mapsto (C_\alpha f_u)(y)$ lies in $L^1(0,\infty)$. On the frequency side, rewriting \eqref{eq:return} in $\xi(v)$ gives density $K_\alpha(u,v)/\omega(v)$, which is continuous and integrable against $\dd\xi(v)=\omega(v)\dd v$ by \eqref{eq:kernel} (since $w=\pi/\alpha>1$). Ordinary Fourier sine inversion therefore yields
\[
 \int_0^\infty f_v(y)(C_\alpha f_u)(y)\dd y = \frac{\pi}{2\omega(v)}\,K_\alpha(u,v).
\]

On the quadrant $\{x<\ell,y>0\}$, the bounded solution to $(\Delta-k^2)u=0$ with data $\sin(\xi y)$ on $S_\ell$ and $0$ on $\{(x,0):x<\ell\}$ is $e^{-(\ell-x)\sqrt{k^2+\xi^2}}\sin(\xi y)$. Evaluating at $x=0$ and applying sine inversion in $y'$ gives the crossing kernel
\[
 T_\ell(y,y')=\frac2\pi\int_0^\infty e^{-\ell\omega(u)}f_u(y)f_u(y')\omega(u)\dd u.
\]
Substitute this integral into every $T_\ell$ factor in \eqref{eq:cyclic}. Absolute integrability on $(0,\infty)^{4j}\times(0,\infty)^{2j}$ holds by bounding $|f_u|\le 1$ and using $\int_0^\infty C_\gamma\mathbf{1}(y)\dd y<\infty$ ($\gamma\in\{\alpha,\beta\}$) together with $\int_0^\infty e^{-\ell\omega(u)}\omega(u)\dd u<\infty$. Applying Fubini's theorem to integrate out the height coordinates $y_1,\ldots,y_{4j}$ via the sine-inversion formula cancels each factor $2\omega/\pi$ and yields (writing $\gamma_i=\alpha$ for odd $i$, $\gamma_i=\beta$ for even $i$, and $u_{2j+1}=u_1$)
\[
 \Tr\bigl((C_\alpha T_\ell C_\beta T_\ell)^j\bigr)
 =\int_{(0,\infty)^{2j}}\prod_{i=1}^{2j}\Bigl[e^{-\ell\omega(u_i)}K_{\gamma_i}(u_i,u_{i+1})\Bigr]\dd u_1\cdots\dd u_{2j}.
\]
Because $K_\alpha$ and $K_\beta$ are uniformly bounded by a constant $C$ independent of $k,\ell$, the $j$th integral is at most $\bigl(C\int_0^\infty e^{-k\ell\cosh u}\dd u\bigr)^{2j}$. Since $\cosh u\ge 1+u^2/2$, this is at most $C_1^{2j}e^{-2jk\ell}(k\ell)^{-j}$, so summing over $j\ge 2$ gives $O(e^{-4k\ell})$ as $k\to\infty$. The $j=1$ term is $I_{\alpha\beta}(k\ell)$, proving \eqref{eq:first}.
\end{proof}

\section{Analytic separation of coincident side lengths}\label{sec:separation}

Suppose several sides of $P$ share the same length $\ell$. In the transform $\Fcal_{\ell,\alpha,\beta}(k)$, their leading contributions combine into a linear combination of the double integrals $I_{\alpha\beta}(k\ell)$ over the distinct unordered angle pairs $\{\alpha,\beta\}$ occurring at length $\ell$. Taking only the leading power of $k\ell$ yields a single number and cannot resolve multiple pairs. Instead, we show that the complete asymptotic expansions of $I_{\alpha\beta}(\lambda)$ as $\lambda\to\infty$ are linearly independent.

\begin{theorem}[Separation at one length]\label{thm:mixture}
As $\lambda\to\infty$, the functions $I_{\alpha\beta}(\lambda)$ associated with distinct unordered pairs $\{\alpha,\beta\}\subset(\pi/2,\pi)$ (including diagonal pairs $\alpha=\beta$) have linearly independent complete asymptotic expansions after removing $e^{-2\lambda}$. Equivalently, no nontrivial finite linear combination of these functions is $O(e^{-2\lambda}\lambda^{-m})$ for every $m\in\N$.
\end{theorem}

\subsection{Reduction to a one-dimensional convolution}\label{subsec:conv-reduction}
Put $W(x)=(1-e^{-2x})^{-1/2}=x^{-1/2}g_0(x)$ for $x>0$, where $g_0(x)=\sqrt{x/(1-e^{-2x})}$, and set
\[
 f_\alpha(x)=R_\alpha\bigl(2\operatorname{arcosh}(e^x)\bigr) \qquad (x\ge 0).
\]
Notice that $g_0(x)$ is strictly positive and real analytic along the entire real axis $\R$, with $g_0(0)=1/\sqrt{2}$ (its only singularities lie at $x=\pi i k$, $k\in\Z\setminus\{0\}$).

\begin{lemma}[Laplace convolution representation]\label{lem:conv}
For all $\alpha,\beta\in(\pi/2,\pi)$ and $\lambda>0$,
\begin{equation}\label{conv}
 I_{\alpha\beta}(\lambda)=4\int_0^\infty e^{-2\lambda e^x}G_{\alpha\beta}(x)\dd x, \qquad
 G_{\alpha\beta}=(Wf_\alpha f_\beta)*W - (Wf_\alpha)*(Wf_\beta),
\end{equation}
where $*$ denotes convolution on $(0,\infty)$. Each $G_{\alpha\beta}$ is real analytic on $[0,\infty)$ and grows at most linearly as $x\to\infty$. Consequently, if $\sum_{i\le j}c_{ij}I_{\alpha_i\alpha_j}(\lambda)=O(e^{-2\lambda}\lambda^{-m})$ for all $m\in\N$, then $\sum_{i\le j}c_{ij}G_{\alpha_i\alpha_j}(x)=0$ identically near $x=0$.
\end{lemma}

\begin{proof}
In \eqref{eq:first}, substitute $r=(u+v)/2$ and $s=(u-v)/2$, so $\dd u\dd v=2\dd r\dd s$ over $\{r>|s|\}$, $\cosh u+\cosh v=2\cosh r\cosh s$, and $K_\alpha(u,v)=R_\alpha(2s)-R_\alpha(2r)$. Since $(R_\alpha(2s)-R_\alpha(2r))(R_\beta(2s)-R_\beta(2r))$ is even in $s$ and symmetric in $(r,s)$, folding $s\in(-r,r)$ onto $(0,r)$ multiplies by $2$, and extending from $\{r>s>0\}$ to $\{r,s>0\}$ multiplies by $1/2$, giving
\[
 I_{\alpha\beta}(\lambda)=2\int_0^\infty\!\!\int_0^\infty e^{-2\lambda\cosh r\cosh s}\bigl(R_\alpha(2s)-R_\alpha(2r)\bigr)\bigl(R_\beta(2s)-R_\beta(2r)\bigr)\dd s\dd r.
\]
Substitute $e^y=\cosh r$ and $e^z=\cosh s$ ($y,z>0$), so $\dd r=W(y)\dd y$ and $\dd s=W(z)\dd z$. Expanding the product $(f_\alpha(z)-f_\alpha(y))(f_\beta(z)-f_\beta(y))$ and using symmetry between $y$ and $z$ collapses $f_\alpha(z)f_\beta(z)+f_\alpha(y)f_\beta(y)$ into $2(Wf_\alpha f_\beta)*W(y+z)$ and $-f_\alpha(z)f_\beta(y)-f_\alpha(y)f_\beta(z)$ into $-2(Wf_\alpha)*(Wf_\beta)(y+z)$, yielding \eqref{conv}.

Because $\cosh r=1+2\sinh^2(r/2)$ and $R_\alpha(v)$ is real analytic and even in $v$, $f_\alpha(x)=R_\alpha(2\operatorname{arcosh}(e^x))$ is a real analytic function of $e^x-1$ near $0$, hence real analytic on $[0,\infty)$. Rescaling each convolution at $x>0$ by $t=xv$ ($0<v<1$) produces the fixed integrable weight $\dd v/\sqrt{v(1-v)}$ multiplied by factors real analytic in $(x,v)$ near $x=0$, so $G_{\alpha\beta}$ is real analytic on $[0,\infty)$. Since $f_\alpha$ is bounded and $W(t)\le C(1+t^{-1/2})$, $G_{\alpha\beta}(x)$ grows at most linearly on $[0,\infty)$. Substituting $y=2(e^x-1)$ in \eqref{conv} gives
\[
 \sum_{i\le j}c_{ij}I_{\alpha_i\alpha_j}(\lambda) = e^{-2\lambda}\int_0^\infty e^{-\lambda y}H(y)\dd y, \qquad H(y)=\frac{4}{2+y}\sum_{i\le j}c_{ij}G_{\alpha_i\alpha_j}\bigl(\log(1+y/2)\bigr).
\]
If $H$ were nonzero as a germ at $0$, its first nonzero Taylor term $c y^m$ ($c\ne 0$) would yield by Watson's lemma a leading term $c\,m!\,e^{-2\lambda}\lambda^{-m-1}$, contradicting the hypothesis. Thus $H\equiv 0$ near $0$, and hence $\sum_{i\le j}c_{ij}G_{\alpha_i\alpha_j}\equiv 0$ near $0$.
\end{proof}

\subsection{Leading poles of the angle profiles}\label{subsec:poles}
For distinct angles $\alpha_1,\ldots,\alpha_n\in(\pi/2,\pi)$, write $f_i=f_{\alpha_i}$ and $G_{ij}=G_{\alpha_i\alpha_j}$.

\begin{lemma}[Analytic continuation and simple poles of $f_\alpha$]\label{lem:poles}
For each $\alpha\in(\pi/2,\pi)$, the function $f_\alpha(x)$ extends meromorphically across $x=0$ to $x<0$ via
\begin{equation}\label{eq:f-neg}
 f_\alpha(x)=\frac{wz}{2\pi}\,\frac{1}{1-(1+z^2)\sin^2\bigl(w\arccos(e^x)\bigr)} \qquad (x<0),
\end{equation}
where $w=\pi/\alpha\in(1,2)$ and $z=\tan(\pi(w-1)/2)$. Its closest singularity to $0$ on $(-\infty,0)$ is a simple pole at
\[
 a_\alpha = \log\sin\alpha < 0,
\]
with nonzero residue $\operatorname{Res}_{a_\alpha}f_\alpha$. Because $\alpha\mapsto a_\alpha$ is strictly decreasing on $(\pi/2,\pi)$, distinct angles have distinct leading poles, and the germs $1,f_1,\ldots,f_n$ at $0$ are linearly independent.
\end{lemma}

\begin{proof}
For $x<0$, $e^x\in(0,1)$ and $\cosh(i\arccos(e^x))=e^x$, so evenness of $R_\alpha$ continues $R_\alpha(2\operatorname{arcosh}(e^x))$ to $R_\alpha(2i\arccos(e^x))$, which is \eqref{eq:f-neg}. Note that $1+z^2=\sec^2(\pi(w-1)/2)=\csc^2(w(\alpha-\pi/2))$, with $w(\alpha-\pi/2)=\pi(1-w/2)\in(0,\pi/2)$. As $x$ decreases from $0$, $\phi=\arccos(e^x)$ increases strictly from $0$ toward $\pi/2$, so $w\phi$ increases from $0$ to $w\pi/2\in(\pi/2,\pi)$. The denominator in \eqref{eq:f-neg} vanishes for the first time when $\sin(w\phi)=\sin(w(\alpha-\pi/2))$, i.e., at $\phi=\alpha-\pi/2\in(0,\pi/2)$, where $e^x=\cos(\alpha-\pi/2)=\sin\alpha$, giving $x=a_\alpha=\log\sin\alpha<0$. Differentiating the denominator at $x=a_\alpha$ yields a nonzero derivative because $2w(\alpha-\pi/2)\in(0,\pi)$ and $\frac{\dd}{\dd x}\arccos(e^x)=-\cot(\alpha-\pi/2)<0$; thus the pole is simple with nonzero residue.

If $c_0+\sum_{i=1}^n c_i f_i(x)=0$ near $0$, order the angles so that $a_{\alpha_1}>a_{\alpha_2}>\cdots>a_{\alpha_n}$. Continuing the identity to $(a_{\alpha_1},0]$ and letting $x\downarrow a_{\alpha_1}$ forces $c_1=0$, since $f_1$ blows up while $1,f_2,\ldots,f_n$ remain bounded; repeating successively gives $c_1=\cdots=c_n=0$ and hence $c_0=0$.
\end{proof}

\subsection{Endpoint singularities and extraction of angle pairs}\label{subsec:endpoint-sing}
\begin{proof}[Proof of Theorem~\ref{thm:mixture}]
Fix distinct angles $\alpha_1<\alpha_2<\cdots<\alpha_n$ in $(\pi/2,\pi)$ so that their leading poles satisfy $a=a_1>a_2>\cdots>a_n$ ($a_i=a_{\alpha_i}$). By Lemma~\ref{lem:conv}, it suffices to assume that $\sum_{1\le i\le j\le n} c_{ij}G_{ij}(x)=0$ as a germ at $0$ and deduce $c_{ij}=0$ for all $i\le j$.

Rescaling the convolution at $x\in(0,\infty)$ by $t=x(1-v)$ expresses
\[
 G_{ij}(x)=\int_0^1\frac{g_0(x(1-v))\,g_0(xv)}{\sqrt{v(1-v)}}\,f_i\bigl(x(1-v)\bigr)\Bigl[f_j\bigl(x(1-v)\bigr)-f_j(xv)\Bigr]\dd v.
\]
Because $g_0$ is real analytic on all of $\R$ and $f_1,\ldots,f_n$ are analytic on $(a,\infty)$, every argument $x(1-v)$ and $xv$ stays inside $(a,\infty)$ whenever $x>a$. Thus each $G_{ij}$ extends real analytically to $(a,\infty)$, and the identity $\sum_{i\le j}c_{ij}G_{ij}(x)=0$ persists on $(a,0]$.

Set $X=-x\in(0,A)$ where $A=-a>0$, and change variables $y=Xv\in(0,X)$ (avoiding any global branch cuts):
\[
 G_{ij}(-X)=\int_0^X\frac{g_0(y-X)g_0(-y)}{\sqrt{(X-y)y}}\,f_i(y-X)\bigl[f_j(y-X)-f_j(-y)\bigr]\dd y.
\]
Put $h=A-X\downarrow 0$, so $y-X=a+y+h$. Note that for $2\le i\le j$, all poles satisfy $a_i,a_j<a$, so every factor $f_i,f_j$ remains analytic on $[a,0]$ and hence $G_{ij}(-X)$ is real analytic in $h$ in a neighborhood of $h=0$.

Consider first $G_{11}(-X)$. On a small fixed interval $[0,\epsilon]$ ($0<\epsilon<A/2$), substituting $y=hs$ gives
\[
 \int_0^\epsilon\frac{g_0(y-X)g_0(-y)}{\sqrt{(X-y)y}}\,f_1(y-X)^2\dd y
 = h^{-3/2}\frac{g_0(a)g_0(0)}{\sqrt{A}}\bigl(\operatorname{Res}_a f_1\bigr)^2\int_0^\infty\frac{\dd s}{\sqrt{s}(1+s)^2} + O(h^{-1/2})
\]
with nonzero leading coefficient. Indeed, multiplying the original integrand by $\sqrt y\,(y+h)^2$ gives a function analytic in $(y,h)$ near $(0,0)$, equal to $g_0(a)g_0(0)(\operatorname{Res}_a f_1)^2/\sqrt A+O(y+h)$. The error is bounded in absolute value after integration by $C\int_0^\epsilon y^{-1/2}(y+h)^{-1}\dd y\le C\pi h^{-1/2}$. Extending the rescaled leading integral from $\epsilon/h$ to infinity contributes only $O(1)$ after multiplication by $h^{-3/2}$. The remaining part of $f_1(y-X)^2$ on $[\epsilon,X]$ stays bounded, while the cross term $f_1(y-X)f_1(-y)$ has separated simple poles near $y=0$ and $y=X$, contributing at most $O(h^{-1/2})$ (Figure~\ref{fig:poles-cycle}(a)). Likewise, every mixed pair $G_{1j}$ ($j>1$) is $O(h^{-1/2})$ as $h\downarrow 0$. Consequently, multiplying by $h^{3/2}$ and letting $h\downarrow 0$ forces $c_{11}=0$.

Next examine $G_{1j}(-X)$ for $j>1$. Since $a_j<a$, $f_j$ is analytic on $[a,0]$, so the only pole of the integrand occurs at $y=0$ in $f_1(y-X)$. Parameterizing $[\epsilon,X]$ by $y=\epsilon+(X-\epsilon)u$ ($u\in[0,1]$) shows that $\int_\epsilon^X$ is real analytic in $h$ near $h=0$. On $[0,\epsilon]$, write the integrand as $y^{-1/2}(y+h)^{-1}B_j(y,h)$, where
\[
 B_j(y,h)=\frac{g_0(a+y+h)g_0(-y)}{\sqrt{A-h-y}}\bigl[(y+h)f_1(a+y+h)\bigr]\bigl[f_j(a+y+h)-f_j(-y)\bigr]
\]
is real analytic in $(y,h)$ near $(0,0)$. Writing $B_j(y,h)=B_j(-h,h)+(y+h)C_j(y,h)$ with $C_j$ analytic near $(0,0)$ makes $\int_0^\epsilon y^{-1/2}C_j(y,h)\dd y$ analytic at $h=0$. For the leading piece, substitute $y=hu^2$ into the explicit integral:
\[
 \int_0^\epsilon\frac{\dd y}{\sqrt{y}(y+h)}
 =\frac{2}{\sqrt{h}}\arctan\sqrt{\frac{\epsilon}{h}}
 =\frac{\pi}{\sqrt{h}}-\frac{2}{\sqrt{h}}\arctan\sqrt{\frac{h}{\epsilon}}.
\]
Because $h^{-1/2}\arctan\sqrt{h/\epsilon}$ is analytic near $h=0$ and
\[
 B_j(-h,h)=\frac{g_0(a)g_0(h)}{\sqrt{A}}\bigl(\operatorname{Res}_a f_1\bigr)\bigl[f_j(a)-f_j(h)\bigr],
\]
the entire nonanalytic part of $\sum_{j=2}^n c_{1j}G_{1j}(-X)$ near $h=0$ is
\[
 \frac{\pi g_0(a)\operatorname{Res}_a f_1}{\sqrt{Ah}}\,g_0(h)\sum_{j=2}^n c_{1j}\bigl[f_j(a)-f_j(h)\bigr].
\]
For a real analytic function $\psi(h)$ near $0$, $\psi(h)/\sqrt{h}$ can be real analytic near $0$ only if $\psi\equiv 0$ (since $\psi(h)^2$ would vanish to both an even and an odd order at $h=0$). Because $g_0(0)=1/\sqrt{2}\ne 0$, it follows that $\sum_{j=2}^n c_{1j}f_j(h)=\sum_{j=2}^n c_{1j}f_j(a)$ identically near $h=0$. By the linear independence of $1,f_2,\ldots,f_n$ from Lemma~\ref{lem:poles}, $c_{1j}=0$ for all $j>1$. Deleting index $1$ and repeating inductively yields $c_{ij}=0$ for all $i\le j$.
\end{proof}

\subsection{Reconstruction of the side-angle multiset and boundary cycle}\label{subsec:reconstruction}
\begin{proof}[Proof of Theorem~\ref{thm:endpoint}]
Let $Q\in\Kcal$ satisfy $Q\sim P$. By Corollary~\ref{cor:common-cutoff}, $Q$ is a polygon whose turns are all at most $\theta<\pi/2$, whose shortest side equals $a(P)=a$, and for which \eqref{eq:range} holds with the common cutoff $d=a\,c(\theta)$.

We claim that the multisets $\{(\ell,\{\alpha,\beta\})\}$ of $P$ and $Q$ coincide for all lengths $\ell<d$. Reflecting $B_1$ to $-B_1$ in \eqref{eq:signal} shows that $D_{\ell,\alpha,\beta}=D_{\ell,\beta,\alpha}$. By Lemma~\ref{lem:single-rate}, every term of length at least $d$ is $O(e^{-r^2/t})$ for each $0<r<d$. Canceling all matching triples $(\ell,\{\alpha,\beta\})$ with $\ell<d$ from the sums in \eqref{eq:range} for $P$ and $Q$, suppose for contradiction that a discrepancy remains below $d$, and let $\ell<d$ be the smallest length at which the two multisets differ. Because $E_P(t)=E_Q(t)$, choosing $r$ with $\ell<r<d$ gives
\begin{equation}\label{eq:cancel-diff}
 \sum_{\{\alpha,\beta\}} m_{\alpha\beta} D_{\ell,\alpha,\beta}(t)
 +\sum_{\ell'>\ell,\,\ell'<d} \sum_{\{\alpha,\beta\}} m'_{\ell',\alpha\beta} D_{\ell',\alpha,\beta}(t)
 = O(e^{-r^2/t}) \qquad (t\downarrow 0),
\end{equation}
where $m_{\alpha\beta}\in\Z$ are not all zero and each $m'_{\ell',\alpha\beta}\in\Z$. Choose $r'\in(\ell,r)$. Splitting the transform \eqref{eq:mass} of the right-hand side of \eqref{eq:cancel-diff} at $t=1$ bounds the $t\ge 1$ tail by $O(e^{-k^2})$ (since $D_{\tilde\ell,\alpha,\beta}(t)=O(t)$ for $t\ge 1$), while on $(0,1)$ the inequality $k^2 t+(r')^2/t\ge 2kr'$ together with the remaining decay $\exp(-(r^2-(r')^2)/t)$ bounds the integral by $O(e^{-2kr'})$.

On the left-hand side of \eqref{eq:cancel-diff}, Proposition~\ref{prop:first-trip} shows that every term with $\ell'>\ell$ has transform $O(e^{-2k\ell'})$, and the higher round trips at length $\ell$ are $O(e^{-4k\ell})$. Since $\min\{r',\ell',2\ell\}>\ell$ for all finitely many $\ell'>\ell$ in \eqref{eq:cancel-diff}, the nonzero integer combination $\sum_{\{\alpha,\beta\}} m_{\alpha\beta}I_{\alpha\beta}(k\ell)$ is $O(e^{-2k\ell}k^{-m})$ for every $m\in\N$ as $k\to\infty$. This contradicts Theorem~\ref{thm:mixture}. Hence the multisets agree for all $\ell<d$.

By \eqref{eq:criterion}, every side of $P$ satisfies $\ell_i(P)\le b<a\,c(\theta)=d$, so the lengths of all recovered sides already sum to $L(P)$. Since $L(Q)=L(P)$, there is zero perimeter left for any side of $Q$ of length at least $d$. Thus the full multisets $\{(\ell,\{\alpha,\beta\})\}$ of $P$ and $Q$ coincide.

Now assume that the turns $\delta_1,\ldots,\delta_N$ of $P$ are pairwise distinct; equivalently, its interior angles $\gamma_k=\pi-\delta_k$ are pairwise distinct. In the multiset $\{(\ell,\{\alpha,\beta\})\}$, each angle $\gamma_k$ occurs twice as an endpoint label (on two distinct sides, since adjacent turns are unequal). Form the $2$-regular graph whose vertices are the $N$ distinct angle labels and whose edges join the two endpoint angles of each side, marked with its length (Figure~\ref{fig:poles-cycle}(b)). Because $Q$ has the identical multiset of $N$ sides and endpoint labels, every vertex of $Q$ must carry a distinct angle from $\{\gamma_1,\ldots,\gamma_N\}$, and the boundary of $Q$ traces a single Hamiltonian cycle in the same graph. Since the graph itself is a single $N$-cycle (realized by $\partial P$), $\partial Q$ traverses the same cyclic order of side lengths and turns up to reversal. Starting from a vertex and unit tangent aligned by an orientation-preserving isometry (or reflection if traversed in reverse) determines $Q$ uniquely up to congruence. Hence $P\in\Gcal$.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{minipage}[t]{.51\linewidth}
\centering\small\bfseries\color{inknavy} (a) Endpoint integral near $s=A$\par\vspace{5pt}\normalfont
\begin{tikzpicture}[mechanism,x=.92cm,y=.92cm]
\path[use as bounding box] (-0.5,-1.1) rectangle (8.3,4.2);
\begin{scope}
 \draw[axisline] (0,0)--(3.9,0) node[right] {$s$};
 \draw[axisline] (0,0)--(0,3.6) node[above] {$y$};
 \draw[inkrust,dashed] (3.1,-.1)--(3.1,3.35) node[above] {$s=A$};
 \draw[inkslate,densely dotted] (0,3.1)--(3.1,0);
 \draw[inkslate!72] (0,1.1)--(1.1,0);
 \draw[inkslate!72] (0,1.85)--(1.85,0);
 \draw[secondaryline] (0,2.55)--(2.55,0);
 \node[rotate=-45,inkteal,fill=white,inner sep=1.5pt] at (1.275,1.275) {$s+y=X$};
 \fill[inkteal] (2.55,0) circle (2pt);
 \draw[inkslate] (2.55,-.12)--(2.55,-.58) (3.1,-.12)--(3.1,-.58);
 \draw[inkrust,<->] (2.55,-.4)--(3.1,-.4);
 \node[inkrust] at (2.825,-.78) {$h$};
 \node[inkslate,below] at (1.0,-.28) {$X\uparrow A$};
\end{scope}
\begin{scope}[shift={(4.45,0)}]
 \node[anchor=west,inknavy,font=\small\bfseries] at (0,3.35) {Model singularities};
 \draw[inkteal,line width=1pt] (.05,3.02)--(3.85,3.02);
 \node[anchor=west,inknavy] at (0,2.52) {Mixed pair \quad $G_{1j}$ ($j>1$)};
 \node[anchor=west,inkteal] at (0,1.85) {$\displaystyle\int_0^\epsilon\!\frac{\dd y}{\sqrt y\,(y+h)}\sim \pi h^{-1/2}$};
 \draw[softgrid] (.05,1.25)--(3.85,1.25);
 \node[anchor=west,inknavy] at (0,0.82) {Diagonal \quad $G_{11}$};
 \node[anchor=west,inkteal] at (0,0.12) {$\displaystyle\int_0^\epsilon\!\frac{\dd y}{\sqrt y\,(y+h)^2}\sim \frac{\pi}{2}h^{-3/2}$};
\end{scope}
\end{tikzpicture}
\end{minipage}
\hfill
\begin{minipage}[t]{.45\linewidth}
\centering\small\bfseries\color{inknavy} (b) Cycle from distinct turns\par\vspace{5pt}\normalfont
\begin{tikzpicture}[mechanism,x=.92cm,y=.92cm]
\path[use as bounding box] (-3,-2.2) rectangle (3,2.75);
\coordinate (a) at (0,1.98);
\coordinate (b) at (-1.70,.68);
\coordinate (c) at (-1.18,-1.22);
\coordinate (d) at (1.12,-1.22);
\coordinate (e) at (1.74,.69);
\draw[domainline,fill=inknavy!6] (a)--(b)--(c)--(d)--(e)--cycle;
\draw[accentline,line width=2.1pt] (a)--(b);
\foreach \p/\lab/\anc in {a/\gamma_0/above,b/\gamma_1/left,c/\gamma_2/below left,d/\gamma_3/below right,e/\gamma_4/right}{
 \fill[inkteal] (\p) circle (2.4pt);
 \node[inkteal,\anc=2pt] at (\p) {$\lab$};}
\node[inkrust,anchor=south east] at (-.92,1.42) {$\ell_1$};
\node[inknavy,anchor=east] at (-1.62,-.27) {$\ell_2$};
\node[inknavy,below] at (0,-1.23) {$\ell_3$};
\node[inknavy,anchor=west] at (1.53,-.25) {$\ell_4$};
\node[inknavy,anchor=south west] at (.88,1.34) {$\ell_5$};
\node[inkrust,align=center] at (0,.48) {$\ell_1\longleftrightarrow\{\gamma_0,\gamma_1\}$};
\end{tikzpicture}
\end{minipage}
\caption{(a) In the continued convolution $G_{ij}(-X)$, $s=X-y$ approaches the first pole $s=A$ of $f_1(-s)$ at distance $A-s=h+y$; a double pole yields $h^{-3/2}$, while mixed pairs yield $h^{-1/2}$ multiplied by an analytic function recording the partner angle. (b) When vertex turns are pairwise distinct, each interior angle label $\gamma_k$ has degree two and pairing equal labels reconstructs the boundary cycle.}
\label{fig:poles-cycle}
\end{figure}

\section{Density in constant-measurement slices and Baire genericity}\label{sec:density}

We now prove Theorem~\ref{thm:generic}. The proof has two ingredients: constructing dense polygons satisfying Theorem~\ref{thm:endpoint} inside every noncircular slice $\Kcal(A_0,L_0)$, and showing that separated isospectral partners form closed subsets of $\Kcal$.

\subsection{Smooth strictly convex approximation on a slice}\label{subsec:smooth-slice}
\begin{lemma}[Smooth density on $\Kcal(A_0,L_0)$]\label{lem:smooth-slice}
If $4\pi A_0<L_0^2$, then smooth strictly convex bodies with strictly positive curvature are dense in $\Kcal(A_0,L_0)$.
\end{lemma}

\begin{proof}
Fix $K\in\Kcal(A_0,L_0)$, translated so that $0\in K^\circ$. Put $\rho=L_0/(2\pi)$ and $p=h_K$. Since $\int p\dd\theta=\int\dd S_p=L_0=2\pi\rho$, the Minkowski convex combination $p_t=\rho+(1-t)(p-\rho)$ ($0\le t\le 1$) defines a convex body of perimeter $L_0$ arbitrarily close to $K$ in $d_H$ as $t\downarrow 0$. Using $\int\rho(p-\rho)\dd\theta=0$ and $Q(p-\rho)=A_0-\pi\rho^2$, polarization gives
\[
 \pi\rho^2-Q(p_t)=(1-t)^2(\pi\rho^2-A_0),
\]
so $Q(p_t)>A_0$ for all $t\in(0,1]$.

To perturb the area strictly below $A_0$ while fixing the perimeter, apply $(x,y)\mapsto(e^u x,e^{-u}y)$ ($u\in\R$) to $K$. This preserves area $A_0$ and yields perimeter
\[
 L(u)=\int_{\partial K}\sqrt{e^{2u}\tau_1^2+e^{-2u}\tau_2^2}\dd s,
\]
where $\tau=(\tau_1,\tau_2)$ is the a.e.\ unit tangent to $\partial K$. Writing each integrand as $F(u)=\sqrt{a+b}$ with $a=e^{2u}\tau_1^2$ and $b=e^{-2u}\tau_2^2$ gives $F''=2F-(a-b)^2/F^3\ge F>0$, so $L(u)$ is strictly convex in $u$. Hence at least one of $L(u),L(-u)$ strictly exceeds $L_0$ for any small $u\ne 0$; rescaling that deformed body to perimeter $L_0$ leaves it arbitrarily close to $K$ and strictly reduces its area below $A_0$.

Convolve both nearby support functions (one with area $>A_0$, one with area $<A_0$) in angle with a smooth nonnegative approximate identity, add a small positive constant $\delta>0$ so that $(p''+p)\ge\delta>0$, and rescale to perimeter $L_0$. The resulting bodies $K_+^\delta,K_-^\delta$ are smooth with strictly positive curvature and perimeter $L_0$; by Hausdorff continuity of area and perimeter, for $\delta$ sufficiently small they remain arbitrarily close to $K$ and satisfy $|K_+^\delta|>A_0>|K_-^\delta|$. Linear interpolation between $h_{K_-^\delta}$ and $h_{K_+^\delta}$ preserves smoothness, positive curvature, perimeter $L_0$, and proximity to $K$; by the intermediate value theorem, an intermediate body lies in $\Kcal(A_0,L_0)$.
\end{proof}

\subsection{Isoperimetric area correction at fixed turns}\label{subsec:slice-correction}
\begin{proposition}[Dense determined polygons on a slice]\label{prop:dense-slice}
For every $A_0,L_0>0$ with $4\pi A_0\le L_0^2$, the set $\Gcal\cap\Kcal(A_0,L_0)$ is dense in $\Kcal(A_0,L_0)$.
\end{proposition}

\begin{proof}
When $4\pi A_0=L_0^2$, $\Kcal(A_0,L_0)$ consists solely of the disk of radius $L_0/(2\pi)$, which is uniquely determined in $\Kcal$ by the isoperimetric inequality and \eqref{eq:heat-general}. Assume henceforth that $4\pi A_0<L_0^2$. By Lemma~\ref{lem:smooth-slice}, it suffices to approximate a smooth body $K\in\Kcal(A_0,L_0)$ with strictly positive curvature $\kappa\ge\kappa_{\min}>0$.

For each large integer $N\ge 5$, inscribe an $N$-gon in $\partial K$ at equal arclength increments $h=L_0/N$. Writing $w_{i+1}-w_i=\int_{ih}^{(i+1)h}\tau(s)\dd s$ and expanding
\[
 |w_{i+1}-w_i|^2=\int_{ih}^{(i+1)h}\!\!\int_{ih}^{(i+1)h}\Bigl(1-\frac12|\tau(s)-\tau(t)|^2\Bigr)\dd s\dd t = h^2+O(h^4)
\]
shows that all chord lengths are $h+O(h^3)$ uniformly, while positive curvature ensures turns satisfying $c_0 h\le\delta_i\le C_0 h$ uniformly for constants $c_0,C_0>0$ depending on $K$. For any two distinct turn indices $i\ne j$ modulo $N$, since $N\ge 5$, the vertex triples $(v_i,v_{i+1},v_{i+2})$ and $(v_j,v_{j+1},v_{j+2})$ cannot coincide and at least one triple contains an outer vertex absent from the other; varying that vertex changes its turn while leaving the other turn fixed. Thus the locus where any two turns coincide is a proper real-analytic subvariety of the open neighborhood of strictly convex $N$-gons within $h^3$ of the inscribed vertices. Picking a perturbed $N$-gon within $h^3$ of the inscribed vertices avoids all $\binom{N}{2}$ equalities while changing side directions by $O(h^2)$ and chord lengths by $O(h^3)$, preserving strict convexity. Rescaling to perimeter $L_0$ (a factor $1+O(h^2)$) gives a strictly convex polygon $P_N$ of perimeter $L_0$, pairwise distinct turns $\delta_i=O(h)$, uniform side lengths $h+O(h^3)$, and $P_N\to K$ in $d_E$.

To restore area $A_0$ without changing any turn, circumscribe a polygon $U_N$ about a disk centered at $0$ using the exact side normals $n_1,\ldots,n_N$ of $P_N$, choosing its radius $r_N$ so that $\per(U_N)=L_0$. Since the $i$th side of $U_N$ has length $r_N(\tan(\delta_{i-1}/2)+\tan(\delta_i/2))$ and $\delta_i=O(h)$ sums to $2\pi$,
\[
 r_N=\frac{L_0}{2\sum_i\tan(\delta_i/2)}\longrightarrow\rho=\frac{L_0}{2\pi}, \qquad
 |U_N|=\frac12 r_N L_0\longrightarrow \pi\rho^2>A_0.
\]
Let $b,u\in\R^N$ be the support vectors of $P_N$ and $U_N$ on $(n_1,\ldots,n_N)$, so $u=r_N\mathbf{1}$ and $u^T\Lop(b-u)=r_N(L_0-L_0)=0$. Hence for every $s\in\R$,
\begin{equation}\label{eq:exact-slice}
 Q\bigl(u+s(b-u)\bigr)=|U_N|+s^2 Q(b-u)=|U_N|-s^2\bigl(|U_N|-|P_N|\bigr),
\end{equation}
evaluating $Q(b-u)$ at $s=1$. Because $|P_N|\to A_0$ and $|U_N|\to\pi\rho^2>A_0$, for all sufficiently large $N$ the ratio inside
\[
 s_N=\left(\frac{|U_N|-A_0}{|U_N|-|P_N|}\right)^{1/2}\longrightarrow 1
\]
is positive. Note that $s_N$ may exceed $1$ (when $|P_N|>A_0$), so we verify convexity directly rather than relying on convex interpolation. The formal edge lengths of $u+s_N(b-u)$ are
\[
 \bigl(\Lop(u+s_N(b-u))\bigr)_i = \ell_i(P_N) + (s_N-1)\bigl(\ell_i(P_N)-\ell_i(U_N)\bigr) = h\bigl(1+o(1)\bigr)
\]
uniformly in $i$, because $\ell_i(P_N)=h+O(h^3)$ and $\ell_i(U_N)=O(h)$ while $s_N\to 1$. Hence for large $N$, all formal edge lengths are strictly positive, so the sine interpolant of $u+s_N(b-u)$ defines an actual convex polygon $V_N$ with the exact same normals $n_1,\ldots,n_N$ and pairwise distinct turns $\delta_i$ as $P_N$, perimeter $L_0$ by linearity, and area $A_0$ by \eqref{eq:exact-slice}. Since $P_N$ and $U_N$ are uniformly bounded, $|u+s_N(b-u)-b|_\infty=o(1)$ and therefore $V_N\to K$ in $d_E$. Finally,
\[
 \frac{\max_i\ell_i(V_N)}{\min_i\ell_i(V_N)}\longrightarrow 1, \qquad
 \sum_i g(\delta_i) \le \left(\sum_i\delta_i\right)\max_i\frac{\delta_i}{\pi-\delta_i} = 2\pi\max_i\frac{\delta_i}{\pi-\delta_i}\longrightarrow 0,
\]
so \eqref{eq:criterion} holds with $\theta=\pi/3$ ($c(\pi/3)=3/2$) for all large $N$. Theorem~\ref{thm:endpoint} yields $V_N\in\Gcal\cap\Kcal(A_0,L_0)$.
\end{proof}

\subsection{Closure of non-unique spectral fibers and Baire genericity}\label{subsec:closure-baire}
Let $0<\lambda_1(P)\le\lambda_2(P)\le\cdots$ be the Dirichlet eigenvalues of $H_P$ repeated according to multiplicity.

\begin{lemma}[Continuity of eigenvalues and closedness of separated fibers]\label{lem:closed-fibers}
Each eigenvalue $\lambda_j(P)$ is continuous on $(\Kcal,d_E)$. For every $\epsilon>0$, the set
\[
 F_\epsilon = \{P\in\Kcal : \exists Q\in\Kcal,\ Q\sim P,\ d_E(P,Q)\ge\epsilon\}
\]
is closed in $\Kcal$.
\end{lemma}

\begin{proof}
If $d_E(P_n,P)\to 0$, choose representatives with $d_H(P_n,P)\to 0$ and translate $P$ so that $r_0\D\subseteq P$ for some $r_0>0$. Uniform convergence $\|h_{P_n}-h_P\|_\infty\to 0$ gives $(1-\eta_n)P\subseteq P_n\subseteq(1+\eta_n)P$ with $\eta_n\to 0$. Domain monotonicity and scaling $\lambda_j(cP)=c^{-2}\lambda_j(P)$ yield $\lambda_j(P_n)\to\lambda_j(P)$.

If $P_n\in F_\epsilon$ converges to $P\in\Kcal$, pick isospectral partners $Q_n\in\Kcal$ with $d_E(P_n,Q_n)\ge\epsilon$. Since $Q_n\sim P_n$, Theorem~\ref{thm:polygon} gives $|Q_n|=|P_n|\to |P|>0$ and $\per(Q_n)=\per(P_n)\to\per(P)$. Because every planar convex body satisfies $\diam Q_n\le\frac12\per(Q_n)$, translating each $Q_n$ to contain $0$ keeps $\{Q_n\}$ inside a fixed disk. By the Blaschke selection theorem \cite[Theorem~1.8.7]{Schneider2014}, a subsequence of $Q_n$ converges in $d_H$ to a compact convex set $Q$ with $|Q|=|P|>0$, so $Q\in\Kcal$. Continuity of eigenvalues gives $Q\sim P$, and continuity of $d_E$ gives $d_E(P,Q)\ge\epsilon$. Hence $P\in F_\epsilon$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:generic}]
By definition, $\Gcal=\bigcap_{m=1}^\infty(\Kcal\setminus F_{1/m})$. By Lemma~\ref{lem:closed-fibers}, each $\Kcal\setminus F_{1/m}$ is open in $\Kcal$, and its intersection with $\Kcal(A_0,L_0)$ is open in the relative topology of $\Kcal(A_0,L_0)$. By Proposition~\ref{prop:dense-slice}, $\Gcal\cap\Kcal(A_0,L_0)$ is dense in every nonempty slice $\Kcal(A_0,L_0)$, and since $\Kcal$ is the union of all such slices, $\Gcal$ is dense in $\Kcal$ as well. Thus $\Gcal$ is a dense $G_\delta$ in $\Kcal$ and $\Gcal\cap\Kcal(A_0,L_0)$ is a dense $G_\delta$ in $\Kcal(A_0,L_0)$.
\end{proof}

\begin{corollary}[Residual nonpolygonal uniqueness]\label{cor:nonpolygon}
Both $\Kcal$ and every slice $\Kcal(A_0,L_0)$ are Baire spaces. In $\Kcal$ and in every noncircular slice $\Kcal(A_0,L_0)$ ($4\pi A_0<L_0^2$), the set of nonpolygonal bodies in $\Gcal$ is residual (and hence dense).
\end{corollary}

\begin{proof}
The space of all nonempty compact convex sets in $\R^2$ modulo isometries is complete under $d_E$: any Cauchy sequence has a subsequence with summable successive distances, for which representatives can be chosen with summable Hausdorff distances, converging to a compact convex limit. Because area is continuous in $d_E$, $\Kcal=\{|P|>0\}$ is an open subset of a complete metric space and hence Baire; moreover, every slice $\Kcal(A_0,L_0)$ is compact by Blaschke selection and thus Baire. For each $M\ge 3$, convex polygons with at most $M$ vertices form a closed subset of $\Kcal$ with empty interior (by Lemma~\ref{lem:smooth-slice} and approximation by smooth bodies on every slice). Taking the union over $M$ shows that all polygons form a meagre subset, so removing them from a dense $G_\delta$ leaves a residual dense set.
\end{proof}

\subsection{Finite-spectrum resolution on compact families}\label{subsec:finite-resolution}
When only finitely many eigenvalues are known up to small error, a compact subset of $\Gcal$ remains distinguishable in $d_E$ against all of $\Kcal$ without assuming equal area or perimeter.

\begin{proposition}[Finite spectral stability]\label{prop:resolution}
For every compact subset $\mathcal{C}\subset\Gcal$ and every $\epsilon>0$, there exist $m\in\N$ and $\eta>0$ such that for all $P\in\mathcal{C}$ and all $Q\in\Kcal$,
\[
 \max_{1\le j\le m}\left|\log\frac{\lambda_j(Q)}{\lambda_j(P)}\right| < \eta \quad\Longrightarrow\quad d_E(P,Q) < \epsilon.
\]
\end{proposition}

\begin{proof}
Suppose the assertion fails, and take counterexamples $P_n\in\mathcal{C}$, $Q_n\in\Kcal$ with $m=n$, $\eta=1/n$, and $d_E(P_n,Q_n)\ge\epsilon$. Passing to a subsequence, $P_n\to P\in\mathcal{C}$ in $d_E$, so $\lambda_j(Q_n)\to\lambda_j(P)$ for every fixed $j\ge 1$. Because exact perimeter equality is absent here, we derive compactness of $\{Q_n\}$ directly from two eigenvalue bounds.

First, every convex body $K\in\Kcal$ of inradius $r=\rin(K)$ lies in a strip of width at most $3r$. Indeed, let $B(x_0,r)\subseteq K$ be an inscribed disk of maximum radius, and let $C$ be the compact set of outer unit normals to $K$ at the contact points $\partial B(x_0,r)\cap\partial K$. Then $0\in\conv C$; otherwise a hyperplane separating $0$ from $\conv C$ would supply a unit direction decreasing $x\cdot u$ uniformly for all $u\in C$, allowing a slight translation of $x_0$ followed by expansion of the radius. By Carath\'eodory's theorem, either two opposite normals belong to $C$ (trapping $K$ in a slab of width $2r$) or three normals in $C$ enclose $0$ in the interior of their triangle, so their supporting lines to $B(x_0,r)$ bound a triangle $T\supseteq K$ of inradius $r$. Because the perimeter of a triangle is at most three times its longest side $\ell_{\max}$, its minimal altitude is $2|T|/\ell_{\max}=r\per(T)/\ell_{\max}\le 3r$, placing $K$ inside a strip of width at most $3r$. By domain monotonicity, $\lambda_1(K)\ge \pi^2/(9r^2)$. Since $\lambda_1(Q_n)\to\lambda_1(P)$ is bounded above, translating each $Q_n$ places a common disk $a\D$ ($a>0$) inside every $Q_n$.

Second, rotate each $Q_n$ so that a point farthest from $0$ lies at $(R_n,0)$. If $R_n>a$, the convex hull of $(R_n,0)$ and $\{0\}\times[-a,a]\subset a\D$ contains the rectangle $[0,R_n/2]\times[-a/2,a/2]$. Fix $E>\pi^2/a^2$ and choose $j\in\N$ with $\lambda_j(P)>E$. Testing the Rayleigh quotient by the first $j$ horizontal Dirichlet modes on $[0,R_n/2]$ times the first vertical mode on $[-a/2,a/2]$ gives, for all large $n$,
\[
 E < \lambda_j(Q_n) \le \left(\frac{2\pi j}{R_n}\right)^2 + \frac{\pi^2}{a^2}.
\]
Thus $R_n$ is uniformly bounded. By the Blaschke selection theorem, a subsequence of $Q_n$ converges in $d_H$ to a body $Q\in\Kcal$ (since $a\D\subseteq Q$), satisfying $Q\sim P$ by Lemma~\ref{lem:closed-fibers} and $d_E(P,Q)\ge\epsilon$, contradicting $P\in\Gcal$.
\end{proof}

\section{Obstructions and scope of the reconstruction}\label{sec:limits}

We conclude by recording three concrete limitations of the mechanisms above.

\begin{proposition}[Failure of additivity under adjacent losses]\label{prop:adjacent-counter}
For every regular $N$-gon $P$ with $N\ge 7$, there exists a convex polygon $K$ containing $0$ in its interior for which $D=P\ominus K$ has nonempty interior, two adjacent entries of $w=z-q$ are positive, and the true erosion defect strictly exceeds the sum of single-side squares:
\[
 |D|-Q(z) > \sum_{j=1}^N \frac{(-f_j)_+^2}{2M_{jj}}.
\]
\end{proposition}

\begin{proof}
Set $\delta=2\pi/N$, $m=M_{jj}=2\cot\delta$, and $c=-M_{j,j+1}=\csc\delta$; since $N\ge 7$ gives $3\delta<\pi$ and $\cos\delta>1/2$, we have $m>c>0$. Place the origin at the center of $P$, let $b$ be its support vector, and omit two adjacent normals $n_i,n_{i+1}$. Circumscribe a polygon $D$ about a small centered disk $r_0\D$ using the remaining $N-2$ normals; since $3\delta<\pi$, $D$ is bounded. Let $q$ be the support vector of $D$ at all $N$ original normals, put $w=\epsilon(e_i+e_{i+1})$ ($\epsilon>0$) using coordinate basis vectors, and set $z=q+w$. The intersection of the $N$ half-planes $x\cdot n_j\le z_j$ is precisely $D$, since $z_i,z_{i+1}$ lie strictly above $h_D(n_i),h_D(n_{i+1})$.

Taking $r_0$ sufficiently small makes $b-q>0$ and $\Lop(b-q)>0$ entrywise (since $\Lop b=\ell(P)\mathbf{1}>0$ while $q\to 0$ as $r_0\downarrow 0$). Fix such $r_0$ and take $\epsilon>0$ small enough that $b-z>0$ and $\Lop(b-z)>0$. Then $b-z$ defines a polygon $K$ containing $0$ in its interior with $D=P\ominus K$. Here $f=\Lop z=\Lop q-Mw$ satisfies $f_i=f_{i+1}=-(m-c)\epsilon<0$, while $(\Lop q)_j>0$ and $-(Mw)_j\ge 0$ yield $f_j>0$ for $j\notin\{i,i+1\}$. Consequently,
\[
 |D|-Q(z)=\frac12 w^T M w=(m-c)\epsilon^2 \;>\; \frac{(m-c)^2}{m}\epsilon^2 = \sum_{j=1}^N \frac{(-f_j)_+^2}{2m},
\]
and the strict inequality persists under small perturbations of the configuration.
\end{proof}

For fixed $P$, the polygons $K$ in this example cannot have arbitrarily small diameter, by Lemma~\ref{lem:thresholds}. Proposition~\ref{prop:adjacent-counter} demonstrates why adjacent-constraint interactions must be pushed above the recovery window $[a,b]$; it does not assert that the specific cutoff factor $c(\theta)=\min\{\cot(\theta/2),1+\cos\theta\}$ in \eqref{eq:criterion} is sharp.

\begin{remark}[Repeated turn labels]
Theorem~\ref{thm:mixture} resolves coincident side lengths with full multiplicities, and the proof of Theorem~\ref{thm:endpoint} requires distinctness of the turns $\delta_i$ only in the final step of assembling the boundary cycle from the multiset $\{(\ell,\{\alpha,\beta\})\}$. When a turn occurs more than once, its angle label identifies multiple vertices simultaneously, introducing combinatorial choices in pairing the incoming and outgoing edges at those vertices. Such graph-assembly ambiguity alone does not produce an isospectral pair.
\end{remark}

\begin{remark}[Individual smooth drums]
For the approximating polygons $V_N\to K$ constructed in Proposition~\ref{prop:dense-slice}, the single-edge formula \eqref{eq:range} operates below a length scale of order $L_0/N$ and holds in the limit $t\downarrow 0$ at fixed $N$. While eigenvalue continuity gives $T_{V_N}(t)\to T_K(t)$ at fixed $t>0$, this does not transfer the exponentially small remainder analysis across $N\to\infty$, nor does the spectrum of $K$ yield the spectra of $V_N$. The Baire category argument via the closed sets $F_\epsilon$ handles this non-commutation of limits generically, leaving open the spectral fiber of any individually prescribed smooth convex body; similarly, Proposition~\ref{prop:resolution} presupposes a singleton fiber $P\in\Gcal$ and provides no uniform resolution rate as $\epsilon\downarrow 0$.
\end{remark}

\end{document}